\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\usepackage{enumitem,xcolor}
\usepackage{microtype}
\usepackage[colorlinks,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem*{inputG}{Input}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\R}{\mathbf{R}}
\newcommand{\C}{\mathbf{C}}
\newcommand{\A}{\mathbf{A}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\HH}{\mathbf{H}}
\setlist{itemsep=2pt,topsep=4pt}

\title{Modularity of abelian varieties of $\mathrm{GL}_2$-type\\
over imaginary quadratic fields}
\author{L.~Demb\'el\'e, L.~Dieulefait, N.~Freitas and A.~Pacetti}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent Let $K$ be an imaginary quadratic field. Every unitary Hecke character of $K$
is, up to a factor $|\cdot|^{it}$ and a character of finite order, a power of the
unitary normalization of one algebraic Hecke character, which is the Hecke character
of an abelian variety with complex multiplication. So the twists required by the
converse theorems over $K$ are all of geometric origin, and the prime sum estimates of
the recent preprints of Chen \cite{ChJ} and Goel \cite{Go} apply to them. This is
special to $\Q$ and to imaginary quadratic fields. We record the consequences,
conditionally on those estimates. First, irreducible Artin representations of $G_K$ of
dimension two and three are automorphic. Second, every abelian variety over $K$ of
$\GL_2$-type is modular: the two-dimensional Galois representations attached to it are
automorphic. There is no condition on their determinant, that is, the multiplication
field need not be totally real. The proof combines potential automorphy over CM fields
\cite{ACC}, which gives the meromorphic continuation and the functional equation of the
twisted $L$-functions, the estimates, which exclude poles, and the converse theorem of
Jacquet and Langlands \cite{JL}. The estimates of \cite{Go} are stated for abelian
varieties with real multiplication. In an appendix we show that the compact group
constructed there, for a variety which acquires real multiplication over a cyclic
extension of $K$, has a two-dimensional representation which computes the Frobenius
traces over $K$ itself; this gives the estimates for all abelian varieties of
$\GL_2$-type over $K$. Third, an irreducible residual representation of $G_K$ which
is, up to a twist, the reduction of a representation with Hodge--Tate weights $0$ and
$1$ attached to such an abelian variety is modular of weight two. We do not verify the
estimates; these three results are conditional on them. Finally, independently of the
estimates, we prove that every absolutely irreducible representation
$G_K\to\SL_2(\F_4)$ is modular of weight two, and that so is every absolutely
irreducible representation $G_K\to\GL_2(\F_p)$, for $p=3$ or $5$, whose determinant is
the cyclotomic character times the square of a character with values in
$\F_p^\times$. This uses results of Shepherd-Barron and Taylor \cite{SBT} and of
Caraiani and Newton \cite{CN}.
\end{abstract}

\section{Introduction}

In the note \cite{R} it is shown that the prime sum estimates of \cite{ChJ} and
\cite{Go}, combined with potential modularity and Weil's converse theorem, give the
modularity of abelian varieties over $\Q$ with real multiplication, and from it a proof
of Serre's conjecture over $\Q$. The argument does not extend to a totally real field
$F\ne\Q$, because the converse theorem for $\GL_2$ over $F$ requires the twists by all
the Hecke characters of $F$, and when $F\ne\Q$ there are unitary Hecke characters whose
components at the real places are, up to signs, of the form $x\mapsto|x|^{it_w}$ with
exponents $t_w$ which are not all equal. No power of the norm makes such a character
algebraic: it is not attached to any geometric object, and the estimates say nothing
about it.

By the unitary normalization of an algebraic Hecke character $\phi$ we mean the
unitary character $\phi|\cdot|^{w/2}$, where $w$ is the weight of $\phi$, that is, the
integer such that $|\phi|=|\cdot|^{-w/2}$. The unitary Hecke characters of a number
field which are not of this form, up to a factor $|\cdot|^{it}$, come from the units
of infinite order. So there are none exactly when the unit group is finite, that is,
for $\Q$ and for imaginary quadratic fields. This note carries out the argument for an
imaginary quadratic field $K$. The results are the following. The first two, and the
first part of the third, are conditional on the input \textup{(G$_K$)} stated in
Section \ref{sec:input}.

\begin{itemize}
\item \emph{Artin representations} (Theorem \ref{thm:artin}). For every irreducible
Artin representation $\rho$ of $G_K$ and every unitary Hecke character $\chi$ of $K$
such that $\rho\otimes\chi$ is not of the form $|\cdot|^{it}$, the function
$\Lambda(s,\rho\otimes\chi)$ is entire and its zeros lie on $\re s=\tfrac12$. If
$\dim\rho$ is $2$ or $3$, then $\rho$ is automorphic.
\item \emph{Abelian varieties of $\GL_2$-type} (Theorem \ref{thm:gl2}). Let $A/K$ be an
abelian variety and $E\subset\End^0_K(A)$ a number field of degree $\dim A$, not
necessarily totally real. Then the two-dimensional representations $V_\sigma$ attached
to $A$ and to the embeddings $\sigma$ of $E$ are automorphic. If $V_\sigma$ remains
irreducible on every open subgroup of $G_K$, it corresponds to a cuspidal automorphic
representation of $\GL_2(\A_K)$ of weight two, whose central character is the character
$\varepsilon$ of finite order such that $\det V_\sigma$ is $\varepsilon$ times the
cyclotomic character. In the remaining cases $V_\sigma$ is attached to Hecke
characters, or to an Artin representation twisted by a Hecke character.
\item \emph{Residual representations} (Theorems \ref{thm:serre} and \ref{cor:small}).
Let $\bar\rho:G_K\to\GL_2(\overline{\F}_p)$ be irreducible, and suppose that, up to a
twist, it is the reduction of a representation $V_\sigma$ attached to an abelian
variety of $\GL_2$-type over $K$, with Hodge--Tate weights $0$ and $1$ at both
embeddings of $K$. Then $\bar\rho$ is modular of weight two, in the sense of
Section \ref{sec:serre}. Independently of \textup{(G$_K$)}, every absolutely
irreducible $\bar\rho:G_K\to\SL_2(\F_4)$ is modular, and so is every absolutely
irreducible $\bar\rho:G_K\to\GL_2(\F_p)$ with $p\in\{3,5\}$ such that
$\det\bar\rho=\bar\chi_p\bar\eta^2$ for a character $\bar\eta$ with values in
$\F_p^\times$, where $\bar\chi_p$ is the cyclotomic character modulo $p$. For $p=3$
this condition is that the determinant is cyclotomic.
\end{itemize}

\subsection*{The determinant}
The estimates of \cite{Go} concern abelian varieties with multiplication by a totally
real field of degree equal to the dimension, defined over the base field. For such a
variety the representations $V_\sigma$ have cyclotomic determinant. For an abelian
variety of $\GL_2$-type in general the character $\varepsilon$ is not trivial, and
when it is not the square of a character of finite order no twist of $V_\sigma$ by a
character of finite order has cyclotomic determinant (Remark \ref{rem:square}). The
real multiplication appears over the cyclic extension $K_1$ of $K$ cut out by
$\varepsilon$: over $K_1$ a simple factor of $A$ has real multiplication and carries
the restriction of $V_\sigma$. The construction of \cite[\S2]{Go} applies over an
arbitrary number field, in particular over $K_1$, and it produces a compact group $H$
with a surjection onto a finite Galois group over $\Q$, together with estimates for
all its unitary representations without fixed vectors. In Appendix \ref{sec:app} we
show that the subgroup $H_K$ of $H$ attached to $K$ has a two-dimensional unitary
representation whose values on the Frobenius elements at the places $v$ of $K$ outside
a finite set have the characteristic polynomials of $q_v^{-1/2}V_\sigma(\Frob_v)$. It
is defined by composing the blocks of $H$ with the quaternions of the isogenies, in
characteristic zero, between the conjugates over $K$ of the variety with real
multiplication. With it the estimates of \cite[Theorem 2.2]{Go} give \textup{(G$_K$)}
for $V_\sigma$ and for its twists by Hecke characters, without any condition on
$\varepsilon$. The same argument gives \textup{(G$_K$)} for Artin representations.

\subsection*{Serre's conjecture}
Over an imaginary quadratic field Serre's conjecture is of a different nature than over
$\Q$: there is no parity condition, and a residual representation is expected to
correspond to a Hecke eigenclass in the cohomology of a Bianchi group with coefficients
in characteristic $p$, which need not lift to characteristic zero \cite{Fi,To}. A method
which produces automorphic forms in characteristic zero can only reach the
representations which lift. Section \ref{sec:limits} discusses this, and the other
limits of the method. For the residual representations of Theorem \ref{cor:small},
with values in $\SL_2(\F_4)$, $\GL_2(\F_3)$ and $\GL_2(\F_5)$, the lift is an abelian
surface or an elliptic curve provided by Shepherd-Barron and Taylor \cite{SBT}, and it
can be chosen so that the modularity lifting theorem of Caraiani and Newton \cite{CN}
applies to it; this is why that theorem does not depend on the estimates.

\section{Hecke characters of an imaginary quadratic field}\label{sec:hecke}

Let $K$ be an imaginary quadratic field, with a fixed embedding $K\subset\C$. Write
$|\cdot|$ for the idelic norm of $K$, so that at the complex place $|z|_\C=z\bar z$.
For a finite place $v$ write $q_v$ for the cardinality of the residue field. We write
$G_D$ for the absolute Galois group of a field $D$. All Galois representations are
continuous. We use arithmetic Frobenius elements $\Frob_v$, so that
$\chi_\ell(\Frob_v)=q_v$ for the cyclotomic character $\chi_\ell$ and $v\nmid\ell$,
and we give $\chi_\ell$ the Hodge--Tate weight $1$. For an algebraic Hecke character
$\phi$ which is unramified at $v\nmid\ell$, the $\ell$-adic character attached to
$\phi$ takes at $\Frob_v$ the value of $\phi$ at a uniformizer at $v$.

\begin{lem}\label{lem:hecke}
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a Hecke character $\psi$ of $K$ whose component at the complex place is
$z\mapsto z^{-1}$.
\item Put $\psi_u=\psi|\cdot|^{1/2}$. It is unitary, with component
$z\mapsto(z/|z|_\C^{1/2})^{-1}$ at the complex place. Every unitary Hecke character of
$K$ can be written
\[
\chi=\varepsilon\,\psi_u^{\,k}\,|\cdot|^{it},\qquad k\in\mathbf Z,\ t\in\R,
\]
with $\varepsilon$ of finite order.
\end{enumerate}
\end{lem}

\begin{proof}
(i) Choose an ideal $\mathfrak f$ such that no unit other than $1$ is congruent to $1$
modulo $\mathfrak f$. The map $(\alpha)\mapsto\alpha$, on principal ideals with
$\alpha\equiv1$ modulo $\mathfrak f$, is then well defined. The group of these ideals
has finite index in the group of ideals prime to $\mathfrak f$, and $\C^\times$ is
divisible, so the map extends to a character of that group. A character of the group
of ideals prime to $\mathfrak f$ which sends $(\alpha)$ to $\alpha$ for
$\alpha\equiv1$ modulo $\mathfrak f$ is a Gr\"ossencharakter, and the corresponding
continuous character of the idele class group has component $z\mapsto z^{-1}$ at the
complex place.

(ii) The absolute value of $\psi_u$ is a continuous character of the idele class group
with values in the positive real numbers. It is trivial on the classes of norm one,
which form a compact group, and on $K_\infty^\times=\C^\times$, where $\psi_u$ is
$z\mapsto z^{-1}|z|_\C^{1/2}$. These two subgroups generate the idele class group,
because the norm is surjective on $\C^\times$. So $\psi_u$ is unitary. A unitary
character of $\C^\times$ is of the form
$z\mapsto(z/|z|_\C^{1/2})^{-k}|z|_\C^{it}$. So $\chi\psi_u^{-k}|\cdot|^{-it}$ is trivial
on $K_\infty^\times=\C^\times$ for suitable $k$ and $t$. A continuous character of the
idele class group which is trivial on $K_\infty^\times$ factors through a profinite
group, so it has finite order.
\end{proof}

Thus, up to the factors $|\cdot|^{it}$, the unitary Hecke characters of $K$ are the
finite order characters times the powers of $\psi_u$, which is the unitary
normalization of the algebraic Hecke character $\psi$. The character $\psi_u$ itself is
not algebraic: its component at the complex place is $z\mapsto\bar z/|z|_\C^{1/2}$. For
$k$ even $\psi_u^k|\cdot|^{it}$ is an algebraic character times $|\cdot|^{it}$, and for
$k$ odd it is the algebraic character $\psi^k$ times $|\cdot|^{k/2+it}$. For a number
field $F$ in general the unitary Hecke characters modulo $|\cdot|^{it}$ and modulo
characters of finite order form a group of rank $[F:\Q]-1$, and the unitary
normalizations of the algebraic ones a subgroup of rank $r_2$ at most. These ranks
agree only for $\Q$ and for imaginary quadratic fields; see Remark \ref{rem:fields}.

The character $\psi$ is of geometric origin. Let $\mathfrak f$ be its conductor and
$T$ the field generated by its values on the ideals prime to $\mathfrak f$. Let $h$ be
the exponent of the ray class group modulo $\mathfrak f$. For an ideal $\mathfrak a$
prime to $\mathfrak f$ we have $\mathfrak a^h=(\alpha)$ with $\alpha\equiv1$ modulo
$\mathfrak f$, so $\psi(\mathfrak a)^h=\alpha$ and $\alpha\bar\alpha=(N\mathfrak a)^h$.
Hence $T$ is a number field, generated over $K$ by the values of $\psi$ on
representatives of the ray classes, and $|\nu(\psi(\mathfrak a))|^2=N\mathfrak a$ for
every complex embedding $\nu$ of $T$. So complex conjugation induces on $T$ an
automorphism which is the same in every embedding, and $T$, which contains $K$, is a CM
field. The embeddings of $T$ which extend the fixed embedding of $K$ form a CM type of
$T$ whose reflex field is $K$. By a theorem of Casselman \cite[Theorem 6]{Sh71},
\cite[Theorem 21.4]{Sh98} there is an abelian variety $B_\psi$ over $K$ with complex
multiplication by $T$ of this type, so that $[T:\Q]=2\dim B_\psi$ and
$T\subset\End^0_K(B_\psi)$, whose Hecke character is $\psi$: for every finite place
$\lambda$ of $T$ the group $G_K$ acts on the $\lambda$-adic Tate module, which is free
of rank one over $T_\lambda$, through the $\lambda$-adic character attached to $\psi$,
and at a place $v$ of good reduction the Frobenius endomorphism of the reduction of
$B_\psi$ is the reduction of $\psi(\mathfrak p_v)\in T$. The maximal totally real
subfield $T^+$ of $T$ has degree $\dim B_\psi$, so $B_\psi$ has real multiplication in
the sense of Section \ref{sec:gl2}.

For the convenience of the reader we recall a construction of $B_\psi$. Let $C$ be an
elliptic curve with complex multiplication by $K$ over a finite extension $D$ of $K$.
The group $G_D$ acts on $V_\ell(C)\otimes\overline{\Q}_\ell$ through two characters with
different Hodge--Tate weights, attached to two algebraic Hecke characters of $D$. One
of them has the same components at the infinite places as $\psi\circ N_{D/K}$, so
their quotient has finite order, and after enlarging $D$ it is equal to
$\psi\circ N_{D/K}$. By Frobenius reciprocity the $\ell$-adic character $\psi_\ell$
attached to $\psi$ then occurs exactly once in the Tate module, tensored with
$\overline{\Q}_\ell$, of the restriction of scalars of $C$ from $D$ to $K$. Let
$B_\psi$ be a simple factor over $K$ of this restriction of scalars in whose Tate
module $\psi_\ell$ occurs, and let $Z$ be the center of the division algebra
$\End^0_K(B_\psi)$. By Faltings \cite{Fa} the Tate module of $B_\psi$ is semisimple and
its commutant is $\End^0_K(B_\psi)\otimes\Q_\ell$, which over $\overline{\Q}_\ell$ is a
product of matrix algebras of the same size, indexed by the embeddings of $Z$. As
$\psi_\ell$ occurs once, this size is one. So $\End^0_K(B_\psi)=Z$ is a field, the
components of $V_\ell(B_\psi)\otimes\overline{\Q}_\ell$ at the embeddings of $Z$ are
irreducible and pairwise non-isomorphic, and one of them is $\psi_\ell$. Since the
Tate module is free over $Z\otimes\Q_\ell$, all of them are lines, and
$[Z:\Q]=2\dim B_\psi$. At a place $v\nmid\ell$ of good reduction a Frobenius element
acts on $V_\ell(B_\psi)$ through an element $\pi_v$ of $Z$ which does not depend on
$\ell$, by the argument at the beginning of Section \ref{sec:gl2}; it is the Frobenius
endomorphism of the reduction, and the embedding of $Z$ which gives $\psi_\ell$ sends
$\pi_v$ to $\psi(\mathfrak p_v)$. The elements $\pi_v$ generate $Z$, because two
embeddings of $Z$ which agree on them give isomorphic components. Their images
$\psi(\mathfrak p_v)$ generate $T$: every ray class modulo $\mathfrak f$ contains
ideals which are products of such $\mathfrak p_v$, the values of $\psi$ on two ideals
of the same class differ by an element of $K$, and $K$ is generated by an element
$\alpha\equiv1$ modulo $\mathfrak f$ whose ideal is such a product. So this embedding
identifies $Z$ with $T$, and the other components of the Tate module are given by the
conjugates of $\psi$.

\section{The analytic input}\label{sec:input}

We consider two kinds of representations of $G_K$, in the unitary normalization.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An irreducible Artin representation $\rho$ of $G_K$. For $v$ unramified put
$t_j(v)=\Tr\rho(\Frob_v^{\,j})$.
\item The representation $V_\sigma$ attached to an abelian variety $A/K$ of
$\GL_2$-type and to an embedding $\sigma$ of its multiplication field, as in
Section \ref{sec:gl2}, assumed strongly irreducible. For $v$ of good reduction let
$\alpha_v,\beta_v$ be the eigenvalues of $\Frob_v$ on $V_\sigma$ divided by
$\sqrt{q_v}$, for a prime $\ell$ not below $v$; they do not depend on $\ell$. One has
$|\alpha_v|=|\beta_v|=1$ and $\alpha_v\beta_v=\varepsilon_0(\Frob_v)$, where
$\varepsilon_0$ is the character of finite order of Lemma \ref{lem:gl2}. Put
$t_j(v)=\alpha_v^j+\beta_v^j$.
\end{enumerate}
Let $M$ denote $\rho$ or $V_\sigma$, let $\varepsilon$ be a Hecke character of finite
order and $k\in\mathbf Z$, and let $S$ be a finite set of finite places of $K$
containing the places of bad reduction of $A$ in case \textup{(b)} and the places
where $\rho$, $\varepsilon$ or $\psi$ is ramified. Put
\begin{equation}\label{eq:b}
b(v,j)=\varepsilon(v)^j\,\psi_u(v)^{jk}\,t_j(v)\qquad(v\notin S,\ j\ge1).
\end{equation}
We say that the triple $(M,\varepsilon,k)$ is \emph{exceptional} if
$M\otimes\varepsilon\psi_u^k$ is the trivial character, that is, in case \textup{(a)}
with $\dim\rho=1$, $k=0$ and $\rho\varepsilon=1$.

\begin{inputG}[\textup{G}$_K$]
For every triple $(M,\varepsilon,k)$ which is not exceptional, with $y=j\log q_v$,
\begin{equation}\label{eq:one}
\re\sum_{\substack{v\notin S,\ j\ge1\\ y<X}}(X-y)(\log q_v)\,b(v,j)\,e^{-(1/2+it)y}
\ \le\ C\,X\log(2+|t|)\qquad(X\ge1,\ t\in\R),
\end{equation}
\begin{equation}\label{eq:two}
\sum_{\substack{v\notin S,\ j\ge1\\ q_v^j\le x}}(\log q_v)\,b(v,j)\ \ll\ \sqrt x\,\log^2(2x),
\end{equation}
where the constants depend on $M$, $\varepsilon$, $k$ and $S$.
\end{inputG}

Removing from $S$, or adding to it, finitely many places changes the left hand sides by
$O(X)$ and $O(\log 2x)$, so the statement does not depend on $S$; compare
\cite[Corollary 2.3]{Go} and \cite[Remark 4]{R}. Write $M^\vee$ for the dual of $M$ in
the unitary normalization: it is $\rho^\vee$ in case \textup{(a)}, and
$V_\sigma\otimes\varepsilon_0^{-1}$ in case \textup{(b)}. The numbers attached by
\eqref{eq:b} to the dual triple, which is $(\rho^\vee,\varepsilon^{-1},-k)$ in case
\textup{(a)} and $(V_\sigma,\varepsilon_0^{-1}\varepsilon^{-1},-k)$ in case
\textup{(b)}, are the complex conjugates of the $b(v,j)$. So \textup{(G$_K$)} for a
triple implies \textup{(G$_K$)} for the dual triple, by complex conjugation and the
change of $t$ into $-t$ in \eqref{eq:one}.

\subsection*{The completed \texorpdfstring{$L$}{L}-functions}
We fix the normalizations. The local Langlands correspondence is normalized so that
uniformizers correspond to geometric Frobenius elements. Put $d=0$ in case
\textup{(a)} and $d=1$ in case \textup{(b)}. For each finite place $v$ of $K$ we choose
a prime $\ell$ not below $v$, the same in all the constructions which involve places
above $v$ of finite extensions of $K$, and an isomorphism
$\iota_\ell:\overline{\Q}_\ell\simeq\C$, compatible in case \textup{(b)} with the
embedding $\sigma$. Let $M_\ell$ be the $\ell$-adic representation, that is, $\rho$ or
$V_\sigma$, let $M_\ell^*$ be its dual, without normalization, and let
\[
\mathcal W_v(M)=\iota_\ell\,\mathrm{WD}_v(M_\ell^*)^{\mathrm{F\text{-}ss}}
\otimes|\cdot|_v^{d/2}
\]
be the Frobenius semisimple Weil--Deligne representation of $M_\ell^*$ at $v$, twisted
by a power of the norm. For $v\notin S$ it is unramified, and the eigenvalues of a
geometric Frobenius element are those of $\rho(\Frob_v)$ in case \textup{(a)} and the
numbers $\alpha_v,\beta_v$ in case \textup{(b)}: passing to the dual and to the
inverse of the Frobenius element cancel. At the complex place we take the trivial
representation of $\C^\times$ of dimension $\dim\rho$ in case \textup{(a)}, and the sum
of the characters $z\mapsto z/|z|$ and $z\mapsto\bar z/|z|$ in case \textup{(b)},
where $|z|=(z\bar z)^{1/2}$. For a unitary Hecke character $\chi$ of $K$ we write
$\Lambda(s,M\otimes\chi)$ for the product over all places of the $L$-factors of these
representations twisted by the components of $\chi$, and
$\epsilon(s,M\otimes\chi)$ for the product of their local constants, with respect to a
fixed nontrivial additive character of $\A_K/K$. Over a finite extension of $K$ we use
the composite of this additive character with the trace.

\subsection*{Source of the input}
Theorem \ref{thm:app} of the appendix deduces \textup{(G$_K$)}, in both cases, from two
statements of \cite{Go}: the construction of a compact group $H$ from a finite family
of abelian varieties with real multiplication over a number field
\cite[Proposition 2.1 and Appendix A]{Go}, and the estimates for the unitary representations of $H$
without fixed vectors \cite[Theorem 2.2]{Go}. Both are stated over an arbitrary number
field. The appendix applies them to the family consisting of the variety $B_\psi$ of
Section \ref{sec:hecke} and of an abelian variety with real multiplication over a
cyclic extension of $K$ which carries the restriction of $V_\sigma$.

In special cases the input is stated in the literature more directly. If the
multiplication field of $A$ is totally real, it is
\cite[Theorem 3.4 and Corollary 2.3]{Go}, applied over the base field $F=K$ and the
extension $D=K$ to the family consisting of $A$ and $B_\psi$. The conventions there
are cohomological: for $k\ge0$ one considers the dual
$N_\ell=(M_\ell\otimes\varepsilon_\ell\otimes\psi_\ell^k)^*$, of weight $w=d+k$, on
which the geometric Frobenius elements, divided by $q_v^{w/2}$, have the power traces
\eqref{eq:b}; for $k<0$ one uses in the same way the complex conjugate of $\psi$,
which is also the character of an eigenline of $B_\psi$ and whose unitary
normalization is $\psi_u^{-1}$. This is a ``pure tensor subquotient'' in the sense of
\cite[\S3.3]{Go},
the family may contain abelian varieties with complex multiplication
\cite[Lemma 3.1]{Go}, and a power of an eigenline of $B_\psi$ is a character of the
group \cite[Lemma 3.3]{Go}. The multiplicity of the trivial representation which
enters \cite[Theorem 3.4]{Go} is zero: it is zero by definition when $w$ is odd, and
when $w$ is even it is the dimension of the invariants of a twist of $N_\ell$ which is
irreducible and not trivial. In case \textup{(a)}, and in case \textup{(b)} when $A$
is an elliptic curve, the input is already in \cite{ChJ}: the representation
$M\otimes\varepsilon\psi^k$ satisfies the hypothesis (1.4) of
\cite[Theorem 1.3]{ChJ}, which allows elliptic curves with complex multiplication
defined over a finite extension, empty tensors and twists of finite image. That theorem
gives \eqref{eq:two}, and \eqref{eq:one} is the inequality (12.6) of \cite{ChJ} for the
induced representation used in its \S13.3.

We use these statements as an input and do not verify them: the results of this note
which depend on \textup{(G$_K$)} are conditional. The two statements of \cite{Go} used
in the appendix rest in turn on the restriction construction of
\cite[Appendices A--F]{Ch}, on the profile estimates of \cite[\S\S11--12]{ChJ}, and on
the estimates of \cite{O}, in particular \cite[Proposition 9.46]{O} and
\cite[Lemma 11.13, (11.8)]{O}. The last one is proved in \cite{O} from the Riemann
hypothesis for the Riemann zeta function; this is \cite[Lemma 3.20]{O}, which is stated
there for all Dedekind zeta functions and whose proof is quoted from other works. See
also \cite[Remark 17]{R}. The statement \cite[Theorem 3.4]{Go} depends in addition on
\cite{OMT}, through \cite[Lemma 3.1]{Go}, and on \cite{GoT}, through
\cite[Lemma 3.2]{Go}. The appendix does not use these two preprints.

\subsection*{What depends on what}
Lemma \ref{lem:hecke}, Lemmas \ref{lem:gl2} and \ref{lem:pol},
Proposition \ref{prop:fe}, Lemma \ref{lem:three}, Theorem \ref{cor:small} and the
results of Section \ref{app:rm} of the appendix do not depend on the estimates.
Theorem \ref{thm:artin} depends on \textup{(G$_K$)} in case \textup{(a)}.
Theorem \ref{thm:gl2} \textup{(i)}, and Theorem \ref{thm:serre} when the lift is
strongly irreducible, depend on \textup{(G$_K$)} in case \textup{(b)}. In
Theorem \ref{thm:gl2} \textup{(ii)} the first alternative, in which $V_\sigma$ is
induced, is unconditional, and so is Theorem \ref{thm:gl2} \textup{(iii)}; the second
alternative of \textup{(ii)} depends on case \textup{(a)}. Theorem \ref{cor:small}
rests on the results of \cite{SBT}, \cite{CN} and \cite{ACC}. By
Theorem \ref{thm:app}, \textup{(G$_K$)} follows from the statements \textup{(H1)} and
\textup{(H2)} of \cite{Go} recalled in the appendix.

\subsection*{From the estimates to entire functions}
The following is the argument of \cite[proof of Theorem 1]{R}, which goes back to
\cite[\S4.2]{Go}.

\begin{prop}\label{prop:entire}
Let $(M,\varepsilon,k)$ be a triple which is not exceptional, and put
$\chi=\varepsilon\psi_u^k$. Suppose that $\Lambda(s,M\otimes\chi)$ is meromorphic on
$\C$ and satisfies a functional equation
\[
\Lambda(s,M\otimes\chi)=\epsilon(s)\,\Lambda(1-s,M^\vee\otimes\chi^{-1})
\]
with $\epsilon(s)$ entire without zeros. Assume \textup{(G$_K$)} for
$(M,\varepsilon,k)$. Then $\Lambda(s,M\otimes\chi)$ is entire and all its zeros lie on
$\re s=\tfrac12$. The same holds for $\chi|\cdot|^{it}$, by translation.
\end{prop}

\begin{proof}
By \eqref{eq:two} and partial summation, with the terms ordered by the size of
$q_v^j$, the series $\sum_{v\notin S,j}b(v,j)q_v^{-js}/j$ converges locally uniformly on
$\re s>\tfrac12$. It is the logarithm of the partial $L$-function, which is therefore
holomorphic without zeros there. The representations $\mathcal W_v(M)$ at the places
of $S$ are tempered, because $\rho$ has finite image in case \textup{(a)} and by the
purity recalled in the proof of Proposition \ref{prop:fe} in case \textup{(b)}, and
the factor at the complex place is a product of functions $\Gamma_\C(s+a)$ with
$a\ge0$. So the omitted factors are holomorphic without zeros on $\re s>0$. Hence
$\Lambda(s,M\otimes\chi)$ is holomorphic without zeros on $\re s>\tfrac12$. The same
holds for $M^\vee\otimes\chi^{-1}$, because \textup{(G$_K$)} holds for the dual triple,
and the functional equation gives it for $\Lambda(s,M\otimes\chi)$ on
$\re s<\tfrac12$.

It remains to exclude poles on the line. Fix $t$ and let $P_t(X)$ be the sum in
\eqref{eq:one} before taking real parts. Let
$D(s)=\sum_{v\notin S,j}(\log q_v)b(v,j)q_v^{-js}$, which is minus the logarithmic
derivative of the partial $L$-function. Since
$z^2\int_y^\infty e^{-zX}(X-y)\,dX=e^{-zy}$, one has
\[
D(\tfrac12+it+z)=z^2\int_0^\infty e^{-zX}P_t(X)\,dX
\]
for $\re z>\tfrac12$, where everything converges absolutely. By \eqref{eq:two} and
partial summation the sum of the terms $(\log q_v)b(v,j)e^{-(1/2+it)y}$ with $y\le X$
is $O((1+|t|)(1+X)^3)$, so $P_t(X)\ll(1+|t|)(1+X)^4$, the right hand side is
holomorphic on $\re z>0$, and the identity extends to this half-plane. For real
$z>0$, \eqref{eq:one} and $z^2\int_0^\infty Xe^{-zX}\,dX=1$ give
$\re D(\tfrac12+it+z)\le C\log(2+|t|)+O_t(z^2)$. A pole of order $m\ge1$ of
$\Lambda(s,M\otimes\chi)$ at $\tfrac12+it$ would give $D(\tfrac12+it+z)=m/z+O(1)$ as
$z\downarrow0$, a contradiction.
\end{proof}

\section{Artin representations}\label{sec:artin}

\begin{thm}\label{thm:artin}
Assume \textup{(G$_K$)} in case \textup{(a)}. Let $\rho$ be an irreducible Artin
representation of $G_K$ and $\chi$ a unitary Hecke character of $K$, such that
$\rho\otimes\chi$ is not of the form $|\cdot|^{it}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The function $\Lambda(s,\rho\otimes\chi)$ is entire, bounded in vertical strips,
and all its zeros lie on $\re s=\tfrac12$.
\item If $\dim\rho=n$ is $2$ or $3$, there is a cuspidal automorphic representation
$\pi$ of $\GL_n(\A_K)$ such that $\pi_v$ corresponds to $\mathcal W_v(\rho)$ at every
place $v$.
\end{enumerate}
\end{thm}

\begin{proof}
(i) By Brauer's theorem $\rho=\sum_in_i\Ind_{G_{K_i}}^{G_K}\theta_i$ with $n_i\in\mathbf Z$
and $\theta_i$ of dimension one. Then
$\rho\otimes\chi=\sum_in_i\Ind(\theta_i\cdot\chi\circ N_{K_i/K})$, so
$\Lambda(s,\rho\otimes\chi)$ is a product of integral powers of completed Hecke
$L$-functions of the fields $K_i$. Each of these is entire of order one, except those
of the characters of the form $|\cdot|^{iu}$, which have this property after
multiplication by the polynomial $(s+iu)(s+iu-1)$. So $\Lambda(s,\rho\otimes\chi)$ is a
quotient of two entire functions of finite order, and it satisfies the functional
equation of Proposition \ref{prop:entire}, in which $\epsilon(s)$ is the product of the
local constants of $\rho\otimes\chi$: this is the functional equation of the
$L$-functions of the representations of the Weil group of $K$
\cite{Del}, \cite[\S3.5]{TaN}. By Lemma \ref{lem:hecke} we may write
$\chi=\varepsilon\psi_u^k|\cdot|^{it}$, and Proposition \ref{prop:entire} shows that
the function is entire with its zeros on the line. An entire function which is a
quotient of entire functions of finite order has finite order, by Hadamard's
factorization theorem. Moreover $\Lambda(s,\rho\otimes\chi)$ is bounded on the line
$\re s=2$, where the Euler product converges absolutely and the factor at infinity is
bounded, and by the functional equation it is bounded on the line $\re s=-1$. By the
Phragm\'en--Lindel\"of principle it is bounded in the strip between these lines, and
in the same way in every vertical strip; compare \cite[proof of Corollary 3]{R}.

(ii) Let $\pi=\bigotimes_v\pi_v$, where $\pi_v$ corresponds to $\mathcal W_v(\rho)$ by
the local Langlands correspondence. Each $\pi_v$ is tempered, hence generic, the
central character of $\pi$ is the idele class character which corresponds to
$\det\rho$, and the Euler product of $L(s,\pi)$ converges absolutely for $\re s>1$. An
idele class character $\omega$ of $K$ is a unitary character times a real power of
the norm, so $L(s,\pi\times\omega)$ is a translate of some
$\Lambda(s,\rho\otimes\chi)$ with $\chi$ unitary, and $\rho\otimes\chi$ is irreducible
of dimension $n\ge2$. By (i), applied also to $\rho^\vee$, these functions and those of
the contragredient are entire and bounded in vertical strips, and they satisfy the
functional equations with the local constants of $\pi\times\omega$, because the local
Langlands correspondence is compatible with twists by characters and preserves the
$L$-factors and the local constants. These are the hypotheses of the converse theorems
of Jacquet and Langlands \cite[Theorem 11.3]{JL} for $n=2$ and of Jacquet,
Piatetski-Shapiro and Shalika \cite{JPSS} for $n=3$, which hold over any number field;
see also \cite[Theorems 3.1 and 3.3]{Co}. They give that $\pi$ is automorphic and
cuspidal.
\end{proof}

\begin{rem}
For $\dim\rho=1$, part (i) concerns the $L$-functions of all the unitary Hecke
characters of $K$, including those of infinite order, except the characters
$|\cdot|^{it}$, whose $L$-functions are translates of the Dedekind zeta function of $K$
and have poles. It is the Riemann hypothesis for these $L$-functions. Write such a
character as $\varepsilon\psi_u^k|\cdot|^{it}$. For $k\ne0$ its $L$-function is, up to
translation, that of a newform over $\Q$ of weight $|k|+1$ with complex multiplication
by $K$. For $k=0$ it is that of a newform of weight one if $\varepsilon$ is not
invariant under $\Gal(K/\Q)$; if it is invariant, $\varepsilon$ extends to a character
of $G_\Q$, and the $L$-function is the product of the two Dirichlet $L$-functions of
its extensions. For newforms of weight two, and their symmetric powers, the statement
is in \cite{Ch}.
\end{rem}

\section{Abelian varieties of \texorpdfstring{$\GL_2$}{GL2}-type}\label{sec:gl2}

Let $A$ be an abelian variety over $K$ of dimension $g$ and $E\subset\End^0_K(A)$ a
number field of degree $g$. We say that $A$ is of $\GL_2$-type and that $E$ is a
multiplication field. We do not assume that $A$ is simple, nor that $E$ is the whole
endomorphism algebra, nor that $E$ is totally real. The Tate module $V_\ell(A)$ is free
of rank two over $E\otimes\Q_\ell$, and for each embedding
$\sigma:E\to\overline{\Q}_\ell$ we put
\[
V_\sigma=V_\ell(A)\otimes_{E\otimes\Q_\ell,\sigma}\overline{\Q}_\ell ,
\]
a two-dimensional representation of $G_K$. We fix an isomorphism
$\overline{\Q}_\ell\simeq\C$ and use it to identify the embeddings of $E$ in
$\overline{\Q}_\ell$ and in $\C$. At a place $v\nmid\ell$ of good reduction the characteristic polynomial of
$\Frob_v$ on $V_\ell(A)$, as a module over $E\otimes\Q_\ell$, has coefficients in $E$
which do not depend on $\ell$. Indeed, for $a\in E$ and $i\ge1$ the trace of
$a\circ\Frob_v^{\,i}$ on $V_\ell(A)$ over $\Q_\ell$ is the trace of an endomorphism of
the reduction of $A$, a rational number independent of $\ell$; and it is the trace
from $E\otimes\Q_\ell$ to $\Q_\ell$ of $a$ times the trace of $\Frob_v^{\,i}$ over
$E\otimes\Q_\ell$. Since the trace form of $E$ is nondegenerate, the traces of
$\Frob_v$ and of $\Frob_v^{\,2}$ over $E\otimes\Q_\ell$ lie in $E$ and do not depend on
$\ell$. So the $V_\sigma$ form a compatible system. We say that $V_\sigma$ is
\emph{strongly irreducible} if its restriction to every open subgroup of $G_K$ is
irreducible.

\begin{lem}\label{lem:gl2}
Suppose that $V_\sigma$ is strongly irreducible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Hodge--Tate weights of $V_\sigma$ are $0$ and $1$ at each embedding of $K$.
\item One has $\det V_\sigma=\chi_\ell\,\varepsilon_0$, where $\chi_\ell$ is the
cyclotomic character and $\varepsilon_0$ is a character of $G_K$ of finite order, with
values in the roots of unity of $E$ and independent of $\ell$.
\item For every place $v\nmid\ell$ of good reduction, the trace $t_v$ of $\Frob_v$ on
$V_\sigma$ satisfies $\overline{t_v}=\varepsilon_0(\Frob_v)^{-1}t_v$. In particular the
traces $t_v$ generate a totally real field if and only if $\varepsilon_0=1$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) For an embedding $\tau$ of $K$ in $\C$ let $m_\sigma(\tau)$ be the multiplicity of
$\sigma$ in the representation of $E$ on $\mathrm{Lie}(A)\otimes_{K,\tau}\C$. By the
Hodge--Tate decomposition of $V_\ell(A)$, which is compatible with the endomorphisms,
the Hodge--Tate weights of $V_\sigma$ at $\tau$ are $1$ with multiplicity
$m_\sigma(\tau)$ and $0$ with multiplicity $2-m_\sigma(\tau)$. The homology
$H_1(A_\tau(\C),\Q)$ has dimension two over $E$, and its complexification is the sum of
$\mathrm{Lie}(A_\tau)$ and of its complex conjugate. Hence
\begin{equation}\label{eq:m}
m_\sigma(\tau)+m_{\bar\sigma}(\tau)=2.
\end{equation}
Since $\mathrm{Lie}(A)$ is a module over $E\otimes_\Q K$, the number $m_\sigma(\tau)$
depends only on the factor of this algebra through which $\sigma\otimes\tau$ factors.
If $E\otimes_\Q K$ is a field, then $m_\sigma(\tau)$ does not depend on $\sigma$, and
\eqref{eq:m} gives $m_\sigma(\tau)=1$. Otherwise $E$ contains a subfield isomorphic to
$K$, which we identify with $K$, and $m_\sigma(\tau)$ takes one value $a$ on the
$\sigma$ with $\sigma|_K=\tau$ and one value $b$ on the others, with $a+b=2$ by
\eqref{eq:m}. If $a=b=1$ we are done. If not, $\mathrm{Lie}(A_\tau)$ is the subspace of
$H_1(A_\tau(\C),\C)$ on which $K$ acts through one of its two embeddings. Then the
complex structure of $H_1(A_\tau(\C),\R)$ is the one given by the action of
$K\otimes\R$, and $A_\tau(\C)$ is isogenous to the $g$-th power of an elliptic curve
with complex multiplication by $K$. So the action of an open subgroup of $G_K$ on
$V_\ell(A)$ is abelian, which contradicts the hypothesis.

(ii) By (i) the character $\chi_\ell^{-1}\det V_\sigma$ has Hodge--Tate weight $0$ at
the places above $\ell$, so it is potentially unramified there. It is unramified at
almost all places, and has finite ramification at the others. By class field theory it
has finite order. Its values at the Frobenius elements are
$q_v^{-1}\det(\Frob_v|V_\sigma)$, which lie in $\sigma(E)$ and come from elements of $E$
independent of $\ell$.

(iii) The eigenvalues $\alpha,\beta$ of $\Frob_v$ have absolute value $\sqrt{q_v}$,
and $\alpha\beta=q_v\varepsilon_0(\Frob_v)$. So
$\overline{\alpha+\beta}=q_v(\alpha+\beta)/\alpha\beta
=\varepsilon_0(\Frob_v)^{-1}(\alpha+\beta)$.
If $\varepsilon_0=1$ this shows that the traces are real in every complex embedding.
Conversely, if the traces are real, then $V_\sigma$ and
$V_\sigma\otimes\varepsilon_0^{-1}$ have the same traces of Frobenius, so they are
isomorphic. An isomorphism commutes with the kernel of $\varepsilon_0$, on which
$V_\sigma$ is irreducible, so it is a scalar by Schur's lemma, and $\varepsilon_0=1$.
\end{proof}

When the multiplication field is totally real we say that $A$ has real multiplication.
The next lemma, which we state over an arbitrary number field because it is used in
this generality in the appendix, shows that then $\varepsilon_0=1$.

\begin{lem}\label{lem:pol}
Let $F$ be a number field, $B$ an abelian variety over $F$ and $P\subset\End^0_F(B)$ a
totally real field of degree $\dim B$. There is a polarization of $B$ defined over $F$
whose Rosati involution fixes $P$ pointwise. For each embedding $\tau$ of $P$ the
component $V_\tau=V_\ell(B)\otimes_{P\otimes\Q_\ell,\tau}\overline{\Q}_\ell$ of the Tate
module is a two-dimensional representation of $G_F$ with cyclotomic determinant, its
Hodge--Tate weights are $0$ and $1$ at each embedding of $F$, and these components are
pairwise orthogonal for the Weil pairing.
\end{lem}

\begin{proof}
Fix an embedding of $F$ in $\C$. The homology $W=H_1(B(\C),\Q)$ is a vector space of
dimension two over $P$, and the alternating $P$-bilinear forms on $W$ form a line over
$P$, spanned by $\Psi$ say. The complex structure $J$ on
$W\otimes\R=\bigoplus_\tau W_\tau$ commutes with $P$, and on each plane $W_\tau$ the
form $\Psi_\tau(Jx,y)$ is symmetric and definite, since $J$ has trace zero and no real
eigenvector. Choose $c\in P$ with the signs which make all the forms
$c\Psi_\tau(Jx,y)$ positive. Then $\Tr_{P/\Q}(c\Psi)$ is a Riemann form, and the Rosati
involution of the corresponding polarization fixes $P$. This polarization is defined
over a finite Galois extension of $F$. The sum of its conjugates is a polarization
defined over $F$, and its Rosati involution still fixes $P$, because the elements of
$P$ are defined over $F$. The Weil pairing of this polarization satisfies
$\langle ex,y\rangle=\langle x,ey\rangle$ for $e\in P$, so the components for
different embeddings are orthogonal and it pairs each $V_\tau$ with itself, which
gives the determinant. Finally, on each plane $W_\tau$ the complex structure $J$ has
the eigenvalues $i$ and $-i$, so each $\tau$ occurs with multiplicity one in the
representation of $P$ on the Lie algebra of $B$ over $\C$, for the chosen embedding of
$F$, which is arbitrary. By the Hodge--Tate decomposition, as in the proof of
Lemma \ref{lem:gl2} \textup{(i)}, the Hodge--Tate weights of $V_\tau$ are $0$ and $1$
at each embedding of $F$.
\end{proof}

Examples of abelian varieties over $K$ with real multiplication are elliptic curves,
the varieties $B_\psi$ of Section \ref{sec:hecke} with the field $T^+$, and abelian
surfaces $B/K$ with quaternionic multiplication, that is, such that $\End^0_K(B)$ is an
indefinite quaternion algebra over $\Q$: such an algebra contains real quadratic
fields. In the last case $V_\ell(B)\otimes_{\Q_\ell}\overline{\Q}_\ell$ is the sum of two copies of a two-dimensional
representation, and $V_\sigma$ is that representation for either $\sigma$. An example
with $\varepsilon_0\ne1$ is the base change to $K$ of the abelian variety over $\Q$
attached by Shimura to a newform of weight two without complex multiplication whose
nebentypus is not trivial: its multiplication field is a CM field, and
$\varepsilon_0$ is the restriction of the nebentypus, which is not trivial because the
nebentypus is even and the quadratic character of $K$ is odd.

\begin{rem}[Real multiplication after a twist]\label{rem:square}
Suppose that $V_\sigma$ is strongly irreducible. For a character $\mu$ of $G_K$ of
finite order the twist $V_\sigma\otimes\mu$ has determinant
$\chi_\ell\varepsilon_0\mu^2$, and the proof of Lemma \ref{lem:gl2} \textup{(iii)}
applies to it: its traces of Frobenius generate a totally real field if and only if
$\varepsilon_0=\mu^{-2}$. In that case $V_\sigma\otimes\mu$ occurs in the Tate module of
the twist by $\mu$ of the abelian variety $A\otimes_{\mathbf Z}\mathbf Z[\zeta_n]$, where
$n$ is the order of $\mu$, and Lemma \ref{lem:rmfactor}, applied over $K$, shows that
it is attached to an abelian variety over $K$ with real multiplication. If $\varepsilon_0$ is not a square, no twist
of $V_\sigma$ by a character of finite order is attached to an abelian variety over
$K$ with real multiplication, by Lemma \ref{lem:pol}.

A character $\varepsilon_0$ of $G_K$ of finite order is the square of a character of
finite order if and only if its local components satisfy
$\varepsilon_{0,v}(-1)=1$ for every finite place $v$. Indeed, the squares in the group
of characters of finite order of $G_K^{\mathrm{ab}}$ are the characters which are
trivial on its elements of order two: such a character factors through the
multiplication by two, and a character of the image of this map, which is a closed
subgroup, extends to the group. Now $G_K^{\mathrm{ab}}$ is the quotient of the group of
finite
ideles by $K^\times$, which is closed in it because the unit group is finite. If the
square of a finite idele $x$ is an element $a$ of $K^\times$, then $a$ is a square at
every place, hence $a=b^2$ with $b\in K^\times$, and $x/b$ has all its components equal
to $\pm1$. So the elements of order two of $G_K^{\mathrm{ab}}$ are the images of the
ideles with components $\pm1$. This condition can fail at the places where
$\varepsilon_0$ is ramified. For this reason the general case is not reduced to the
case of real multiplication over $K$; in the appendix we use instead the real
multiplication which exists over the extension of $K$ cut out by $\varepsilon_0$.
\end{rem}

\begin{prop}\label{prop:fe}
Let $A$, $E$, $\sigma$ be as above, with $V_\sigma$ strongly irreducible, and let
$\chi$ be a unitary Hecke character of $K$. Then $\Lambda(s,V_\sigma\otimes\chi)$, in
the unitary normalization, is a quotient of two entire functions of finite order and
satisfies
\[
\Lambda(s,V_\sigma\otimes\chi)=\epsilon(s,V_\sigma\otimes\chi)\,
\Lambda(1-s,V_\sigma^\vee\otimes\chi^{-1}),\qquad
V_\sigma^\vee\simeq V_\sigma\otimes\varepsilon_0^{-1},
\]
where $\epsilon$ is the product of the local constants and the dual is taken in the
unitary normalization.
\end{prop}

\begin{proof}
We use the normalizations of Section \ref{sec:input}; in particular $V_\sigma^*$
denotes the dual of the $\ell$-adic representation $V_\sigma$, without normalization.

By Lemma \ref{lem:allirr} of the appendix, whose proof applies to every prime $\ell$,
the representations $V_{\sigma_1}$ are strongly irreducible for all the embeddings
$\sigma_1$ of $E$, and by Lemma \ref{lem:gl2} they have Hodge--Tate weights $0$ and
$1$. They are crystalline at the places above $\ell$ where $A$ has good reduction. So
the duals $V_{\sigma_1}^*$ form a strongly irreducible very weakly compatible system of
rank two with Hodge--Tate weights $\{0,1\}$ in the sense of \cite[\S7.1]{ACC}; the
duals are needed because of the conventions used there for Frobenius elements and
Hodge--Tate weights. By \cite[Corollary 7.1.12]{ACC} there is a finite Galois CM
extension $T_1/K$ over which this system is automorphic: there is a cuspidal
automorphic representation $\Pi$ of $\GL_2(\A_{T_1})$, regular algebraic of weight
zero, whose Galois representations \cite{HLTT,Sch}, in the normalization of
\cite{ACC}, are the $V_{\sigma_1}^*|_{G_{T_1}}$.

Let $T'$ be an intermediate field such that $T_1/T'$ is solvable. It is a CM field,
because a subfield of a CM field is totally real or CM, and $T'$ contains $K$. The
representation $V_\sigma^*|_{G_{T'}}$ becomes irreducible and automorphic over $T_1$.
By solvable descent \cite{La}, in the form of \cite[Proposition 6.5.13 (2)]{ACC}, there
is a cuspidal automorphic representation $\pi'$ of $\GL_2(\A_{T'})$, regular algebraic
of weight zero, whose Galois representation is $V_\sigma^*|_{G_{T'}}$: the
representation $\Pi$ is invariant under $\Gal(T_1/T')$ by strong multiplicity one, and
at each cyclic step the descended representation is determined up to a character of
the cyclic quotient, which is fixed by the condition that its Galois representation be
the given one. This holds for one prime $\ell$, hence for all of them, because the
Galois representations attached to $\pi'$ and the $V_{\sigma_1}^*|_{G_{T'}}$ are
semisimple and have the same characteristic polynomials of Frobenius at almost all
places.

We now compare the local parameters. At the infinite places of $T'$, which are
complex, the component of $\pi'$ has the parameter fixed in Section \ref{sec:input},
because $\pi'$ has weight zero. Let $w$ be a finite place of $T'$, and $\ell$ the
prime chosen for the place of $K$ below $w$. By \cite{Va} the Weil--Deligne
representation of $V_\sigma^*$ at $w$ and the one attached to
$\pi'_w\otimes|\det|^{-1/2}$ by the local Langlands correspondence have the same
semisimplification. The Weil--Deligne representation of $V_\sigma^*$ at $w$ is pure
of weight one: the graded pieces of the monodromy filtration on the Tate module of an
abelian variety are given by the toric part and the abelian part of the N\'eron model
over a finite extension \cite[Expos\'e IX]{SGA7}, and this filtration is stable under
$E$. A two-dimensional Frobenius semisimple Weil--Deligne representation which is
pure is determined by its semisimplification: the monodromy operator is nonzero
exactly when the semisimplification is of the form $\phi\oplus\phi|\cdot|$. On the
automorphic side $\pi'_w$ is generic, as a local component of a cuspidal
representation of $\GL_2$, and the Weil--Deligne representation of a generic
representation of $\GL_2(T'_w)$ is determined by its semisimplification by the same
rule, because the representation with semisimplification $\phi\oplus\phi|\cdot|$ and
monodromy zero corresponds to a one-dimensional representation. So the two
Weil--Deligne representations are isomorphic; see also \cite{AN}. In other words
$\pi'_w$ corresponds to $\mathcal W_w(V_\sigma|_{G_{T'}})$, and this representation is
tempered.

By Brauer's theorem the trivial representation of $\Gal(T_1/K)$ is an integral
combination $\sum_jn_j\Ind\theta_j$ of representations induced from characters
$\theta_j$ of subgroups $\Gal(T_1/T_j)$ which are nilpotent, hence solvable; the
fields $T_j$ contain $K$ and are CM. Let $\pi_j$ be the representation $\pi'$ for
$T'=T_j$. At each place $v$ of $K$ the representation $\mathcal W_v(V_\sigma)$, twisted
by the component of $\chi$, is the corresponding combination of the representations
induced from the $\mathcal W_w(V_\sigma|_{G_{T_j}})$, for the places $w$ of $T_j$ above
$v$, twisted by the components of $\theta_j\cdot(\chi\circ N_{T_j/K})$. Since
$L$-factors are invariant under induction we get, as in \cite{Ta} and in
\cite[proof of Corollary 7.1.13]{ACC},
\[
\Lambda(s,V_\sigma\otimes\chi)=\prod_j
\Lambda\bigl(s,\pi_j\otimes\theta_j\cdot(\chi\circ N_{T_j/K})\bigr)^{n_j},
\]
and the same for the duals. The completed $L$-functions of cuspidal automorphic
representations of $\GL_2$ are entire and bounded in vertical strips
\cite[Theorem 11.1]{JL}, they have order at most one, by Stirling's formula in the
half-plane of absolute convergence and by their functional equations, and the
constants of their functional equations are the products of the local constants. The
local constants are inductive in degree zero \cite{Del}: the local constant of the
representation induced from a representation of dimension $m$ of the Weil--Deligne
group of $T_{j,w}$ is the local constant of that representation times the $m$-th power
of a constant which depends only on the extension $T_{j,w}/K_v$ and on the additive
characters. The product of these constants over all the places is one, as one sees by
comparing the functional equations of the Dedekind zeta function of $T_j$ and of the
$L$-function of the representation of $G_K$ induced from the trivial representation
of $G_{T_j}$. So the product of the constants of the functional equations of the
factors is $\epsilon(s,V_\sigma\otimes\chi)$. This gives the meromorphic continuation,
as a quotient of entire functions of finite order, and the functional equation.
Finally, in the unitary normalization the determinant of $V_\sigma$ is
$\varepsilon_0$, so its dual is $V_\sigma\otimes\varepsilon_0^{-1}$.
\end{proof}

\begin{thm}[Modularity of abelian varieties of $\GL_2$-type]\label{thm:gl2}
Let $K$ be an imaginary quadratic field, $A$ an abelian variety over $K$,
$E\subset\End^0_K(A)$ a number field of degree $\dim A$ and $\sigma$ an embedding of
$E$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that $V_\sigma$ is strongly irreducible, and assume \textup{(G$_K$)} for
$V_\sigma$. Then for every unitary Hecke character $\chi$ of $K$ the function
$\Lambda(s,V_\sigma\otimes\chi)$ is entire, bounded in vertical strips, satisfies the
functional equation of Proposition \ref{prop:fe}, and has all its zeros on
$\re s=\tfrac12$. There is a cuspidal automorphic representation $\pi$ of
$\GL_2(\A_K)$, whose central character corresponds to $\varepsilon_0$, such that
$\pi_v$ corresponds to $\mathcal W_v(V_\sigma)$ at every finite place $v$, and
$\pi_\infty$ is the principal series of $\GL_2(\C)$ induced from the characters
$z/|z|$ and $\bar z/|z|$, which has the infinitesimal character of the trivial
representation.
\item Suppose that $V_\sigma$ is irreducible but not strongly irreducible. Then either
$V_\sigma$ is induced from the $\lambda$-adic character of an algebraic Hecke character
of a quadratic extension of $K$, and it corresponds to a cuspidal automorphic
representation of $\GL_2(\A_K)$ by automorphic induction; or
$V_\sigma\simeq\rho\otimes\phi_\lambda$ for an irreducible Artin representation $\rho$
of $G_K$ of dimension two and the $\lambda$-adic character of an algebraic Hecke
character $\phi$ of $K$, and it corresponds to a cuspidal automorphic representation
under \textup{(G$_K$)} in case \textup{(a)} for $\rho$.
\item If $V_\sigma$ is reducible it is the sum of two characters attached to algebraic
Hecke characters of $K$.
\end{enumerate}
In particular, under \textup{(G$_K$)} the $L$-function $L(A,s+\tfrac12)$ of $A$, in
the unitary normalization, is a product of $L$-functions of automorphic
representations of $\GL_2(\A_K)$ and of unitary Hecke characters of $K$.
\end{thm}

\begin{proof}
(i) Write $\chi=\varepsilon\psi_u^k|\cdot|^{it}$ by Lemma \ref{lem:hecke}. The
representation $V_\sigma\otimes\varepsilon\psi_u^k$ has dimension two, so the triple
$(V_\sigma,\varepsilon,k)$ is not exceptional, and \textup{(G$_K$)} holds for it and
for the dual triple. Proposition \ref{prop:fe} gives the meromorphic continuation, as
a quotient of entire functions of finite order, and the functional equation, and
Proposition \ref{prop:entire} gives that the function is entire with its zeros on the
line. As in the proof of Theorem \ref{thm:artin}, it then has finite order, it is
bounded on the lines $\re s=2$ and $\re s=-1$, and it is bounded in vertical strips by
the Phragm\'en--Lindel\"of principle.

Let $\pi=\bigotimes_v\pi_v$ with $\pi_v$ corresponding to $\mathcal W_v(V_\sigma)$ at
the finite places and $\pi_\infty$ as stated. The local components are tempered, hence
infinite-dimensional, and at almost all places they are unramified principal series
induced from unitary characters, so the Euler product of $L(s,\pi)$ converges
absolutely for $\re s>1$. The central character is the Hecke character of finite order
corresponding to $\varepsilon_0$, and the contragredient of $\pi$ is
$\pi\otimes\varepsilon_0^{-1}$. By what precedes, the functions
$L(s,\pi\otimes\omega)$ and $L(s,\pi\otimes\varepsilon_0^{-1}\omega^{-1})$ satisfy the
hypotheses of \cite[Theorem 11.3]{JL} for every idele class character $\omega$ of $K$.
Hence $\pi$ is automorphic and cuspidal.

(ii) Let $H$ be an open normal subgroup of $G_K$ on which $V_\sigma$ is reducible. The
restriction is semisimple, so it is the sum of two characters. If they are distinct
for some $H$, the stabilizer of one of the two lines has index two, and $V_\sigma$ is
induced from a character of $G_{K'}$ for a quadratic extension $K'/K$. This character
is de Rham, so it is the $\lambda$-adic character of an algebraic Hecke character
$\phi'$ of $K'$ \cite[Chapter III]{Se68}, the function $\Lambda(s,V_\sigma\otimes\chi)$
is a Hecke $L$-function of $K'$, and $V_\sigma$ corresponds to the automorphic
representation of $\GL_2(\A_K)$ induced from the unitary normalization of $\phi'$
\cite[\S12]{JL}, which is cuspidal because $V_\sigma$ is irreducible.

If the two characters coincide for every $H$, then $G_K$ has an open normal subgroup
$G_D$ which acts on $V_\sigma$ by scalars, through a character $\mu$. For each
embedding of $K$ the two Hodge--Tate weights of $V_\sigma$ are then equal; let $a$ and
$b$ be their values at the two embeddings. The $\ell$-adic characters attached to
$\psi$ and to its conjugate under $\Gal(K/\Q)$ have Hodge--Tate weights $(1,0)$ and
$(0,1)$ at the two embeddings, so a product $\phi$ of powers of these two Hecke
characters has an $\ell$-adic character $\phi_\lambda$ with weights $(a,b)$. The
character $\mu\cdot\phi_\lambda^{-1}|_{G_D}$ is de Rham with all its Hodge--Tate weights
equal to zero, and it is unramified at almost all places, so it has finite order, as
in the proof of Lemma \ref{lem:gl2} \textup{(ii)}. Hence
$\rho=V_\sigma\otimes\phi_\lambda^{-1}$ has finite image: it is an irreducible Artin
representation of $G_K$ of dimension two, and $V_\sigma\simeq\rho\otimes\phi_\lambda$.
It is automorphic by Theorem \ref{thm:artin}, and so is its twist by the Hecke
character $\phi$.

(iii) By Faltings \cite{Fa} the Tate module of $A$ is semisimple, so $V_\sigma$ is the
sum of two characters of $G_K$. They are de Rham and unramified at almost all places,
hence attached to algebraic Hecke characters \cite[Chapter III]{Se68}.

In cases (ii) and (iii) the description of $V_\sigma$ holds for every prime $\ell$,
with the same Hecke characters and the same Artin representation, because the
representations for different primes are semisimple and have the same characteristic
polynomials of Frobenius at almost all places.
\end{proof}

\begin{rem}\label{rem:known}
For an elliptic curve without complex multiplication, part \textup{(i)} is the
modularity of the curve; elliptic curves with complex multiplication fall under
\textup{(ii)} or \textup{(iii)}. Caraiani and Newton proved that all elliptic curves
over $K$ are modular when the modular curve $X_0(15)$ has finitely many points over
$K$ \cite[Theorem 1.1]{CN}, and that over every imaginary quadratic field an elliptic
curve is modular under a condition on the image of its Galois representation modulo
$3$ or $5$ \cite[Corollary 6.1.1]{CN}; we use this in Section \ref{sec:serre}. The
modularity of all elliptic curves over all imaginary quadratic fields is claimed in
\cite{OM}. For elliptic curves the input is the one of \cite{ChJ}. For abelian
varieties which are base changes from $\Q$, with their multiplication field, the
theorem also follows from the modularity of abelian varieties of $\GL_2$-type over
$\Q$ and base change.
\end{rem}

\section{Residual representations}\label{sec:serre}

Let $\pi$ be a cuspidal automorphic representation of $\GL_2(\A_K)$ whose component at
the complex place is as in Theorem \ref{thm:gl2} \textup{(i)}; we say that $\pi$ has
weight two. For an isomorphism $\iota:\overline{\Q}_p\simeq\C$ there is a semisimple
representation $r_\iota(\pi):G_K\to\GL_2(\overline{\Q}_p)$ such that, at almost all
places $v$, the trace of $r_\iota(\pi)(\Frob_v)$ corresponds by $\iota$ to $\sqrt{q_v}$
times the trace of the Satake parameter of $\pi_v$ \cite{HLTT,Sch}; it is the dual of
the representation attached to $\pi$ in \cite{ACC}. We say that an irreducible
$\bar\rho:G_K\to\GL_2(\overline{\F}_p)$ is \emph{modular}, or modular of weight two, if
it is isomorphic to the reduction of $r_\iota(\pi)\otimes\eta$ for some such $\pi$ and
some character $\eta$ of finite order. Here and below, the reduction of a
representation is the semisimplification of the reduction of a stable lattice. Then
the system of Hecke eigenvalues of $\bar\rho$, at the places which do not divide $p$
or the level, occurs in the cohomology in degree one of the locally symmetric space
of $\GL_2$ over $K$ of a suitable level, with coefficients in $\overline{\F}_p$, and it
lifts to characteristic zero. Indeed $\pi\otimes\eta$ contributes to the cuspidal
cohomology in degree one with constant coefficients \cite{BW}, the cohomology in
degree one with coefficients in the ring of integers of a finite extension of $\Q_p$
has no torsion, and so a Hecke eigenvector in it which is not divisible by a
uniformizer has a nonzero reduction.

\begin{defn}\label{def:lift}
An irreducible representation $\bar\rho:G_K\to\GL_2(\overline{\F}_p)$ is
\emph{liftable to an abelian variety of $\GL_2$-type} if there are an abelian variety
$A/K$, a number field $E\subset\End^0_K(A)$ of degree $\dim A$, an embedding
$\sigma:E\to\overline{\Q}_p$ and a character $\bar\eta:G_K\to\overline{\F}_p^\times$,
such that $\bar\rho\simeq\overline V_\sigma\otimes\bar\eta$, where $\overline V_\sigma$
is the reduction of $V_\sigma$, and such that $V_\sigma$ has Hodge--Tate weights $0$
and $1$ at each embedding of $K$. The last condition holds if $E$ is totally real, by
Lemma \ref{lem:pol}, and if $V_\sigma$ is strongly irreducible, by
Lemma \ref{lem:gl2}.
\end{defn}

\begin{thm}[Liftable representations]\label{thm:serre}
Let $K$ be an imaginary quadratic field. Let $\bar\rho$ be an irreducible
representation of $G_K$ in $\GL_2(\overline{\F}_p)$ which is liftable to an abelian
variety $A$ of $\GL_2$-type, with $V_\sigma$ as in Definition \ref{def:lift}. If
$V_\sigma$ is strongly irreducible, assume \textup{(G$_K$)} for $V_\sigma$. Then
$\bar\rho$ is modular. There is no further condition on the determinant of $\bar\rho$.
\end{thm}

\begin{proof}
Choose an isomorphism $\iota:\overline{\Q}_p\simeq\C$. The representation $V_\sigma$
is irreducible because its reduction is. If it is strongly irreducible,
Theorem \ref{thm:gl2} \textup{(i)} gives $\pi$. If not, its two Hodge--Tate weights at
each embedding are distinct, which excludes the second case of
Theorem \ref{thm:gl2} \textup{(ii)}. So $V_\sigma$ is induced from the character
attached to an algebraic Hecke character $\phi'$ of a quadratic extension $K'$ of $K$,
and we take for $\pi$ the automorphic representation induced from the unitary
normalization of $\phi'$. The Hodge--Tate weights of $\phi'$ at the two embeddings of
$K'$ above a given embedding of $K$ are $0$ and $1$, and $\phi'$ has weight one,
because the eigenvalues of Frobenius on $V_\sigma$ have absolute value $\sqrt{q_v}$.
So the components of $\phi'$ at the two complex places of $K'$ are $z\mapsto z^{-1}$
and $z\mapsto\bar z^{-1}$, and the component of $\pi$ at the complex place of $K$ is
the principal series induced from $z/|z|$ and $\bar z/|z|$, as required. In both cases
$r_\iota(\pi)$ and $V_\sigma$ are semisimple and have the same characteristic
polynomials of Frobenius at almost all places, so they are isomorphic. Let $\eta$ be
the Teichm\"uller lift of $\bar\eta$. Then $\bar\rho$ is the reduction of
$r_\iota(\pi)\otimes\eta$.
\end{proof}

No distinction between solvable and non-solvable image is needed, and there is no
chain of congruences: the hypothesis provides the abelian variety directly. We now
turn to cases in which the abelian variety exists, and in which the conclusion can be
proved without the estimates. The following lemma is also contained in the remark
which follows \cite[Lemma 1.1]{SBT}; see also \cite{LR}. We include a proof.

\begin{lem}\label{lem:three}
Let $k$ be a field of characteristic zero and $\bar\rho:G_k\to\GL_2(\F_3)$ a
representation whose determinant is the cyclotomic character. Then there is an elliptic
curve $C$ over $k$ such that $C[3]\simeq\bar\rho$.
\end{lem}

\begin{proof}
Let $S_0$ be the space of functions on $\mathbf Z/3$ with values in $k$, with
coordinates $x_0,x_1,x_2$, and let $H_0\subset\GL(S_0)$ be the Heisenberg group scheme
of order $27$ generated by the translations, by the multiplications by the characters
of $\mathbf Z/3$ and by $\mu_3$. Its center is $\mu_3$, and $V_0=H_0/\mu_3$ is
isomorphic to $\mathbf Z/3\times\mu_3$, with the nondegenerate alternating pairing
$e_0:V_0\times V_0\to\mu_3$ given by the commutator. The cubic forms invariant under
$H_0$ are the combinations of $x_0^3+x_1^3+x_2^3$ and $x_0x_1x_2$. They form a
two-dimensional space $W_0$, and the corresponding curves form the Hesse pencil, which
has four singular members, all of them triangles. Let $N$ be the normalizer of $H_0$
in $\GL(S_0)$ and $\overline N$ its image in the projective linear group. The group $N$
acts on $W_0$, and it acts on $V_0$ by conjugation, preserving $e_0$. This gives an
exact sequence of finite \'etale group schemes over $k$
\[
1\longrightarrow V_0\longrightarrow\overline N\longrightarrow\SL(V_0)\longrightarrow1 .
\]
It is enough to check the exactness on the points with values in an algebraic closure
of $k$. An element of $N$ which acts trivially on $V_0$ multiplies the elements of
$H_0$ by a character of $V_0$, so it is the product of an element of $H_0$ and of a
scalar, because $e_0$ is nondegenerate and $S_0$ is irreducible. Conversely, let $g$
be an automorphism of $V_0$ which preserves $e_0$. Lifts to $H_0$ of the images by $g$
of a symplectic basis of $V_0$ have order three and the same commutator as lifts of
the basis itself, so $g$ lifts to an automorphism of $H_0$ which is trivial on the
center; this automorphism is induced by an element of $\GL(S_0)$, because $S_0$ is the
only irreducible representation of $H_0$ with its central character. The translation
by $1$ has three
fixed points in the projective plane. They are the vertices of the triangle
$x_0^3+x_1^3+x_2^3=3x_0x_1x_2$ and they lie on no other member of the pencil. Since the
nontrivial elements of $V_0$ are conjugate under $\overline N$, they all act without
fixed points on the nonsingular members of the pencil.

Let $\bar I$ be the image in $\overline N$ of the involution $f(x)\mapsto f(-x)$ of
$S_0$. It is defined over $k$ and its image in $\SL(V_0)$ is $-1$. For $u\in V_0$ one
has $u\bar Iu^{-1}=\bar Iu^{-2}=\bar Iu$. So the centralizer of $\bar I$ in
$\overline N$ meets $V_0$ trivially, and the conjugates of $\bar I$ by $V_0$ are all
the elements of $\overline N$ above $-1$. Since $-1$ is central in $\SL(V_0)$, every
element of $\overline N$ can therefore be multiplied by a unique element of $V_0$ so
as to commute with $\bar I$. Hence the centralizer of $\bar I$ in $\overline N$ maps
isomorphically onto $\SL(V_0)$, and this gives a section
$s:\SL(V_0)\to\overline N$ defined over $k$.

Let $V$ be the Galois module of $\bar\rho$. The hypothesis on the determinant gives an
equivariant nondegenerate alternating pairing $V\times V\to\mu_3$, so $V$ is the twist
of $V_0$ by a cocycle $c$ with values in $\SL(V_0)$. Twisting by the cocycle
$s\circ c$, which has values in $\overline N$, we obtain a form $P$ of the projective
plane over $k$, an action on $P$ of the twist of $V_0$, which is $V$, and a pencil
$\Pi$ of cubic curves in $P$ invariant under $V$. This pencil is a form of the
projective line, and it becomes the Hesse pencil over an algebraic closure $\bar k$.
Choose lifts $n_\gamma\in N(\bar k)$ of the elements $s(c_\gamma)$. Then
$n_\gamma\,\gamma(n_{\gamma'})=a_{\gamma,\gamma'}\,n_{\gamma\gamma'}$ with scalars
$a_{\gamma,\gamma'}$, which form a $2$-cocycle representing the class $\alpha$ of $P$
in the Brauer group of $k$, and $3\alpha=0$. A scalar $a$ acts on $W_0$ by $a^{-3}$,
so the images $m_\gamma$ of the $n_\gamma$ in $\GL(W_0)$ satisfy
$m_\gamma\,\gamma(m_{\gamma'})=a_{\gamma,\gamma'}^{-3}\,m_{\gamma\gamma'}$, and the class
of $\Pi$ is $-3\alpha=0$. Hence $\Pi$ is a projective line over $k$. Since $k$ is
infinite, there is a nonsingular member $D$ of $\Pi$ defined over $k$. It is a curve of
genus one over $k$ on which the nontrivial elements of $V$ act without fixed points.
Over an algebraic closure, an automorphism of a curve of genus one is the composite of
a translation and of an automorphism $u$ which fixes a point, and if $u\ne1$ it has a
fixed point, because $1-u$ is surjective. So $V$ acts on $D$ by translations by points
of order three of its Jacobian $C$. This gives an injective homomorphism from $V$ to
$C[3]$ which is compatible with the action of $G_k$, and $C[3]\simeq V$ because both
groups have order nine.
\end{proof}

\begin{thm}[Small coefficient fields]\label{cor:small}
Let $K$ be an imaginary quadratic field.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every absolutely irreducible representation $\bar\rho:G_K\to\SL_2(\F_4)$ is
modular.
\item Let $p\in\{3,5\}$ and let $\bar\rho:G_K\to\GL_2(\F_p)$ be absolutely irreducible,
with $\det\bar\rho=\bar\chi_p\bar\eta^2$ for a character
$\bar\eta:G_K\to\F_p^\times$, where $\bar\chi_p$ is the cyclotomic character modulo
$p$. Then $\bar\rho$ is modular.
\end{enumerate}
These statements do not depend on \textup{(G$_K$)}.
\end{thm}

For $p=3$ the condition in \textup{(ii)} is that $\det\bar\rho=\bar\chi_3$. The proof
needs a character $\bar\eta$ with values in $\F_p^\times$: when $\det\bar\rho$ is
$\bar\chi_p$ times the square of a character with values in a larger field only, the
twist of $\bar\rho$ with cyclotomic determinant need not be defined over $\F_p$, and
then it is not the $p$-torsion of an elliptic curve.

\begin{proof}
We use the results of Caraiani and Newton \cite{CN}. Their conventions are dual to
ours: the Galois representation which they attach to an automorphic representation
is the dual of the representation $r_\iota$ of this section, their cyclotomic
character has Hodge--Tate weight $-1$, and what we call weight two is weight zero
there.

(i) By a theorem of Shepherd-Barron and Taylor \cite[Theorem 3.4]{SBT}, which is
stated for an arbitrary field of characteristic zero, with an additional conclusion
for number fields, there are an abelian surface $A$ over $K$, a principal
polarization of $A$ and an embedding in $\End_K(A)$ of the ring of integers
$\mathcal O$ of $\Q(\sqrt5)$, compatible with the polarization, such that the action
of $G_K$ on $A[2]$, which is a vector space of dimension two over
$\mathcal O/2\simeq\F_4$, is equivalent to $\bar\rho$, and such that the image of $G_K$
in the group of automorphisms of $A[\sqrt5]\simeq\F_5^2$ contains $\SL_2(\F_5)$. The
multiplication field $\Q(\sqrt5)$ is totally real, so $\bar\rho$ is liftable in the
sense of Definition \ref{def:lift}, and Theorem \ref{thm:serre} gives the modularity
of $\bar\rho$ under \textup{(G$_K$)}. We now prove it without \textup{(G$_K$)}, by
showing that $A$ is modular with the method of \cite[\S6]{CN}.

Let $\sigma_5$ be an embedding of $\Q(\sqrt5)$ in $\overline{\Q}_5$, let
$V=V_{\sigma_5}$, and let $\overline V$ be its reduction. It is the representation of
$G_K$ on $A[\sqrt5]$, because the Tate module $T_5(A)$ is free of rank two over
$\mathcal O\otimes\mathbf Z_5$, which is a discrete valuation ring with uniformizer
$\sqrt5$. By Lemma \ref{lem:pol} the determinant of $V$ is $\chi_5$ and its
Hodge--Tate weights are $0$ and $1$. Since $K\cap\Q(\zeta_5)=\Q$, the determinant of
$\overline V$ is surjective, so the image of $G_K$ on $A[\sqrt5]$ is $\GL_2(\F_5)$
and that of $G_{K(\zeta_5)}$ is $\SL_2(\F_5)$. In particular $\overline V$ is
decomposed generic, by \cite[Lemma 6.2.2]{CN}.

We shall apply the modularity lifting theorem \cite[Theorem 5.2]{CN} to the dual $V^*$
of $V$. At a place $v$ of $K$ above $5$ the restriction of $V^*$ to a decomposition
group is potentially semistable. We divide the places above $5$ into three sets:
$S^{\mathrm{st}}$, where $V^*$ is not potentially crystalline; $S^{\mathrm{ord}}$,
where it is potentially crystalline and potentially ordinary of weight zero, in the
sense of \cite{CN}; and $S^{\mathrm{ss}}$, the others. These properties do not change
when the local field is replaced by a finite extension. By \cite[Proposition 6.1.5]{CN}, applied to $\overline V$, to this
partition and to the field $K(A[\sqrt5],\zeta_3,\zeta_5)$, there are a solvable CM
extension $L/K$, linearly disjoint from this field over $K$, and an elliptic curve
$C$ over $L$ without complex multiplication, which is modular, such that
$C[5]\simeq\overline V|_{G_L}$, such that $\overline V|_{G_L}$ is decomposed generic,
and such that $C$ has split multiplicative, good ordinary and good supersingular
reduction at the places of $L$ above $S^{\mathrm{st}}$, $S^{\mathrm{ord}}$ and
$S^{\mathrm{ss}}$ respectively. Let $\pi_C$ be the cuspidal automorphic representation
of $\GL_2(\A_L)$ attached to $C$. It has weight zero in the sense of \cite{CN} and
trivial central character, and its Galois representation, in the sense of \cite{CN},
is the dual of the Tate module of $C$ \cite[Lemma 6.1.3]{CN}.

We check the hypotheses of \cite[Theorem 5.2]{CN} for the representation
$V^*|_{G_L}$, with $p=5$ and $\pi=\pi_C$. This
representation is unramified at almost all places, its determinant is $\chi_5^{-1}$,
and at the places above $5$ it is potentially semistable with Hodge--Tate weights $0$
and $1$ in the convention of \cite{CN}. Its reduction is the dual of
$\overline V|_{G_L}$. It is decomposed generic, because the dual of a decomposed
generic representation is decomposed generic. By the linear disjointness, the image
of $G_L$ on $A[\sqrt5]$ is still $\GL_2(\F_5)$ and that of $G_{L(\zeta_5)}$ is
$\SL_2(\F_5)$, which is absolutely irreducible. The extension of $L$ cut out by the
projective image does not contain $\zeta_5$: an element of $G_L$ which acts on
$A[\sqrt5]$ as the scalar $2$ acts trivially on the projective image, and it does not
fix $\zeta_5$, because its determinant is $4$. The determinant of the reduction has
order four, so the condition of the theorem on determinants of order three is empty.
The reduction is isomorphic to the reduction of the Galois representation of
$\pi_C$, because $C[5]\simeq\overline V|_{G_L}$. It remains to compare $V^*$ and the
Galois representation of $\pi_C$, which is the dual of the Tate module of $C$, at a
place $w$ of $L$ above a place $v$ of $K$ above $5$. If $v\in S^{\mathrm{ord}}$, both
representations are potentially crystalline and potentially ordinary of weight zero,
and the component of $\pi_C$ at $w$ is unramified, because $C$ has good reduction at
$w$. If $v\in S^{\mathrm{ss}}$, both are potentially crystalline and neither is
potentially ordinary, because the Tate module of an elliptic curve with good
supersingular reduction has its two slopes equal to $\tfrac12$; again the component of
$\pi_C$ at $w$ is unramified. If $v\in S^{\mathrm{st}}$, neither is potentially
crystalline, and $\pi_C$ is ordinary of weight zero at $w$
\cite[Lemmas 6.1.3 and 6.1.7]{CN}. These are the conditions (6a)--(6d) of
\cite[Theorem 5.2]{CN}. The theorem gives a cuspidal automorphic representation of
$\GL_2(\A_L)$, regular algebraic of weight zero, whose Galois representation is
$V^*|_{G_L}$.

Let $M$ be the Galois closure of $L$ over $K$. It is a CM field and $M/K$ is
solvable. The image of $G_M$ on $A[\sqrt5]$ is a normal subgroup of $\GL_2(\F_5)$ with
solvable quotient, so it contains the perfect group $\SL_2(\F_5)$, and $V^*|_{G_M}$ is
irreducible. By solvable base change and descent \cite[Proposition 6.5.13]{ACC}, first
$V^*|_{G_M}$ is automorphic, and then there is a cuspidal automorphic representation
$\pi$ of $\GL_2(\A_K)$, regular algebraic of weight zero, whose Galois representation
in the sense of \cite{ACC}, for an isomorphism $\iota_5:\overline{\Q}_5\simeq\C$, is
$V^*$. Thus $\pi$ has weight two in the sense of this section, and
$r_{\iota_5}(\pi)\simeq V_{\sigma_5}$. Let $\sigma_2$ be an embedding of $\Q(\sqrt5)$
in $\overline{\Q}_2$ which induces the given identification of $\mathcal O/2$ with
$\F_4$, and choose $\iota_2:\overline{\Q}_2\simeq\C$ such that
$\iota_2\sigma_2=\iota_5\sigma_5$. The representations $r_{\iota_2}(\pi)$ and
$V_{\sigma_2}$ are semisimple and have the same characteristic polynomials of
Frobenius at almost all places, so they are isomorphic. The reduction of
$V_{\sigma_2}$ is the representation of $G_K$ on $A[2]$, that is, $\bar\rho$. So
$\bar\rho$ is modular.

(ii) The representation $\bar\rho\otimes\bar\eta^{-1}$ has values in $\GL_2(\F_p)$
and its determinant is $\bar\chi_p$. If it is the reduction of $r_\iota(\pi)$, then
$\bar\rho$ is the reduction of $r_\iota(\pi)\otimes\eta$, where $\eta$ is the
Teichm\"uller lift of $\bar\eta$. So we may assume that $\det\bar\rho=\bar\chi_p$. Let
$q$ be the other prime, so that $\{p,q\}=\{3,5\}$. We claim that there is an elliptic
curve $C$ over $K$ such that $C[p]\simeq\bar\rho$ and such that the image of $G_K$ in
the group of automorphisms of $C[q]$ contains $\SL_2(\F_q)$. Then $C$ has no complex
multiplication, the image of $G_{K(\zeta_q)}$ on $C[q]$ is $\SL_2(\F_q)$, which is
absolutely irreducible, and $C$ is modular by \cite[Corollary 6.1.1]{CN}: there is a
cuspidal automorphic representation $\pi$ of $\GL_2(\A_K)$ of weight two such that
$r_\iota(\pi)$ is isomorphic to $V_p(C)$ \cite[Lemma 6.1.3]{CN}, and $\bar\rho$ is its
reduction.

For $p=5$ the claim is \cite[Theorem 1.2]{SBT}, which is stated for an arbitrary
field of characteristic zero, with the conclusion on $C[3]$ when the field is a number
field. For $p=3$, let $V$ be the Galois module of $\bar\rho$. By
Lemma \ref{lem:three} there is an elliptic curve $C_0$ over $K$ with
$C_0[3]\simeq V$, and we transport the Weil pairing of $C_0$ to $V$. Let $Y_V$ be the
moduli space of the elliptic curves $C$ with an isomorphism $C[3]\simeq V$
compatible with the pairings. It is a smooth curve over $K$ which, over an algebraic
closure, is isomorphic to the modular curve of full level three with fixed Weil
pairing, a curve of genus zero, and it has a rational point, given by $C_0$. So $Y_V$
is an open subset of the projective line over $K$. Let $Y'\to Y_V$ be the finite
\'etale covering which parametrizes the bases of the $5$-torsion of the universal
elliptic curve; it is Galois with group $\GL_2(\F_5)$. Over an algebraic closure of
$K$ it has four connected components, on which the Weil pairing of the basis takes
the four primitive fifth roots of unity as values: each of them is a modular curve of
full level $15$ with fixed Weil pairing, which is connected. The group $G_K$ permutes
these components transitively, because $K\cap\Q(\zeta_5)=\Q$. So $Y'$ is connected,
and by Hilbert's irreducibility theorem there are rational points of $Y_V$ over which
the fibre of $Y'$ is connected, that is, such that $G_K$ acts transitively on the
bases of the $5$-torsion of the corresponding elliptic curve $C$. For such a point
the image of $G_K$ in the group of automorphisms of $C[5]$ is $\GL_2(\F_5)$, and
$C[3]\simeq V$.
\end{proof}

\begin{rem}
The image of an absolutely irreducible representation $G_K\to\SL_2(\F_4)$ is
$\SL_2(\F_4)\simeq A_5$ or a dihedral group of order $6$ or $10$; the other subgroups
of $\SL_2(\F_4)$, including the Borel subgroup $A_4$, are reducible over
$\overline{\F}_2$. So part (i) of Theorem \ref{cor:small} is the case of projective
image $A_5$ in characteristic two, together with these dihedral cases. For solvable image in general, an absolutely
irreducible $\bar\rho$ is the reduction of an Artin representation with the same
image, by the theorem of Fong and Swan, and this Artin representation is automorphic
by Langlands and Tunnell \cite{La,Tu} over any number field. But the corresponding
automorphic representation is not of weight two, so this is modularity in a weaker
sense than the one defined above.
\end{rem}

\section{Limits of the method}\label{sec:limits}

\begin{rem}[Representations which do not lift]
Over $\Q$ an odd irreducible $\bar\rho$ always has a lift of weight two. In the
notation of \cite{CG}, the expected Krull dimension of the deformation ring of fixed
regular weight is $1-\ell_0$. It is $1$ over $\Q$, where $\ell_0=0$, and $0$ over an
imaginary quadratic field, where $\ell_0=1$ and there is no parity condition. This
count is a heuristic: it does not show that a given $\bar\rho$ has no lift of regular
weight. But the expected form of Serre's conjecture over $K$ allows Hecke eigenclasses
in the torsion of the cohomology of Bianchi groups which do not lift to
characteristic zero \cite{Fi,To,CM}. Theorem \ref{thm:serre} says nothing about the
corresponding representations, and no method based on a converse theorem can.
\end{rem}

\begin{rem}[Lifts which are not known to come from abelian varieties]
Suppose only that $\bar\rho$ has a lift $\rho:G_K\to\GL_2(\overline{\Q}_p)$ which is
unramified almost everywhere and de Rham with Hodge--Tate weights $\{0,1\}$ at both
embeddings. Under suitable hypotheses $\rho$ is potentially automorphic by \cite{ACC}.
To apply the argument of Proposition \ref{prop:fe} one needs more: that $\rho$ belongs
to a strongly irreducible compatible system, and the comparison of the local factors
at all places. Moreover the estimates \textup{(G$_K$)} are available only for abelian
varieties. Over $\Q$ one passes from potential modularity to an abelian variety
through a Shimura curve over a totally real field of odd degree
\cite[proof of Theorem 10]{R}. Over a CM field there is no Shimura variety for
$\GL_2$, and no construction of an abelian variety from an automorphic representation
of $\GL_2(\A_K)$ is known. Conjecturally, $\rho$ is attached to an abelian variety over
$K$ of $\GL_2$-type, so that $\bar\rho$ would be liftable in the sense of
Definition \ref{def:lift}. We do not know how to prove this.
\end{rem}

\begin{rem}[The determinant]\label{rem:det}
Theorem \ref{thm:serre} has no hypothesis on the determinant of $\bar\rho$ other than
the existence of the lift; it does not assert that lifts exist. A lift of $\bar\rho$
which is unramified almost everywhere and de Rham with Hodge--Tate weights $\{0,1\}$
has determinant $\chi_p\varepsilon_0$, where $\chi_p$ is the $p$-adic cyclotomic
character and $\varepsilon_0$ is a character of finite order lifting
$\det\bar\rho\cdot\bar\chi_p^{-1}$, by the argument of Lemma \ref{lem:gl2}
\textup{(ii)}, and when $\varepsilon_0$ is not a square no twist of the lift by a
character of finite order has cyclotomic determinant. If such a lift comes from an
abelian variety of $\GL_2$-type, its multiplication field is not totally real, by
Lemma \ref{lem:pol}, and it is covered by Theorem \ref{thm:gl2} through the appendix,
which works over the extension of $K$ cut out by $\varepsilon_0$ and does not need a
square root of $\varepsilon_0$. Over $\Q$ the corresponding difficulty was avoided in
\cite[Proposition 8]{R} by a chain of congruences ending in characteristic two; over
$K$ the tools for such a chain, existence of lifts and of compatible systems, are not
available, and the argument of the appendix replaces it.
\end{rem}

\begin{rem}[Other fields]\label{rem:fields}
Let $F$ be a number field with $r_1$ real and $r_2$ complex places. The identity
component of the norm one idele class group has dimension $r_1+2r_2-1$. Of these
directions, $r_2$ are circles in the complex places, and the characters which are
nontrivial on them can be unitary normalizations of algebraic Hecke characters; the
other $r_1+r_2-1$ come from the units, and the characters which are nontrivial on them
are never of this form. Explicitly, suppose that $r_1+r_2>1$. The vectors
$(\log|u|_w)_w$, where $u$ is a unit and $w$ runs through the infinite places, form a
lattice of rank $r_1+r_2-1$ in the hyperplane of the vectors with sum zero. Choose a
nonzero vector $(t_w)$ in this hyperplane whose scalar products with the vectors of
the lattice lie in $2\pi\mathbf Z$. Then $x\mapsto\prod_w|x_w|_w^{it_w}$ is a character
of $F_\infty^\times$ which is trivial on the units, so it is the component at infinity
of a unitary Hecke character of $F$, and the exponents $t_w$ are not all equal. For
the unitary normalization of an algebraic Hecke character these exponents are zero,
and a factor $|\cdot|^{it}$ changes all of them by the same amount. So every unitary
Hecke character is, up to a factor $|\cdot|^{it}$ and a character of finite order, the
unitary normalization of an algebraic Hecke character only if $r_1+r_2=1$, that is,
for $\Q$ and for imaginary quadratic fields. For a CM field of degree $2n\ge4$ there
remain $n-1$ directions of characters which are not of this form, the same as for its
maximal totally real subfield, and the method fails as it does for totally real
fields other than $\Q$.
\end{rem}

\appendix

\section{The estimates for abelian varieties of \texorpdfstring{$\GL_2$}{GL2}-type}\label{sec:app}

In this appendix we deduce the input \textup{(G$_K$)} of Section \ref{sec:input}, in
cases \textup{(a)} and \textup{(b)} and without any condition on the determinant, from
the construction and the estimates of \cite[\S2]{Go}. The notation is that of the main
text: $K$ is an imaginary quadratic field, $\psi$, $T$, $B_\psi$ are as in
Section \ref{sec:hecke}, and in case \textup{(b)} $A$ is an abelian variety over $K$,
$E\subset\End^0_K(A)$ is a number field of degree $\dim A$, and $\sigma$ is an
embedding of $E$ such that $V_\sigma$ is strongly irreducible, with character
$\varepsilon_0$ as in Lemma \ref{lem:gl2}. We write $K_1$ for the fixed field of the
kernel of $\varepsilon_0$, a cyclic extension of $K$, and
$\Delta=\Gal(K_1/K)$. In case \textup{(a)} we put $K_1=K$.

\begin{thm}\label{thm:app}
Assume the statements \textup{(H1)} and \textup{(H2)} of \cite{Go} recalled in
Section \ref{app:go}. Then \textup{(G$_K$)} holds in case \textup{(a)} for every
irreducible Artin representation of $G_K$, and in case \textup{(b)} for every abelian
variety $A$ over $K$ of $\GL_2$-type and every embedding $\sigma$ of its multiplication
field such that $V_\sigma$ is strongly irreducible.
\end{thm}

The proof occupies the rest of the appendix. Sections \ref{app:go} and
\ref{app:nat} recall the construction of \cite{Go} and derive two formal consequences.
Section \ref{app:rm} constructs an abelian variety $B$ over $K_1$ with real
multiplication which carries $V_\sigma|_{G_{K_1}}$, together with isogenies between
its conjugates over $K$. Section \ref{app:rep} uses them to define the representation
of the group which computes the Frobenius traces of $V_\sigma$ over $K$, and
Section \ref{app:proof} concludes.

\subsection{The construction of \texorpdfstring{\cite{Go}}{[Go]}}\label{app:go}
Let $F$ be a number field. Following \cite[\S2.1]{Go}, a \emph{marked object} over $F$
is an abelian variety $X$ over $F$ with a symmetric rigidified ample line bundle over
$F$, an action over $F$ of a totally real field $P$ of degree $\dim X$ by
endomorphisms up to isogeny which are fixed by the Rosati involution, and a real
embedding $\tau$ of $P$. Given a polarization over $F$ whose Rosati involution fixes
$P$, one obtains a symmetric rigidified ample line bundle representing
twice the polarization by pulling back the Poincar\'e bundle along its
graph. We fix a finite list of
marked objects over $F$ and a finite Galois extension $N/\Q$ which contains $F$ and the
fields of definition of all the homomorphisms between the conjugates of the varieties
in the list; it may be enlarged at will. Put
\[
\Sigma=\Gal(N/\Q),\qquad \Sigma_D=\Gal(N/D)\quad(D\subset N).
\]
For each object $X$ of the list and each label $j=y\Sigma_F\in\Sigma/\Sigma_F$ let $X_j$
be the conjugate of $X$ by $y$, with the transported line bundle, polarization and
action of $P$; the abstract field $P$ and the embedding $\tau$ do not change. For two
labels $j,j'$ of the same object we write $\Hom^0_P(X_j,X_{j'})$ for the space of
$P$-linear homomorphisms up to isogeny, which are defined over $N$, and for $y\in\Sigma$
and $s$ in this space we write ${}^ys\in\Hom^0_P(X_{yj},X_{yj'})$ for its conjugate.
For $s\in\Hom^0_P(X_j,X_{j'})$ let $s^\dagger\in\Hom^0_P(X_{j'},X_j)$ be the adjoint for
the two polarizations. Then $s^\dagger s$ lies in $P$ and is totally positive if
$s\ne0$, and $v+v^\dagger\in P$ for every $P$-linear endomorphism $v$ up to isogeny of
$X_j$; the same holds for the special fibres at a place of good reduction
\cite[(F.1)]{Ch}.

Let $\HH$ be the algebra of Hamilton quaternions. We represent $z+wj\in\HH$ by the
matrix $\left(\begin{smallmatrix}z&w\\-\bar w&\bar z\end{smallmatrix}\right)$, so that
the quaternions of norm one form the group $\mathrm{SU}(2)$, and the reduced trace and
norm of a quaternion are the trace and the determinant of its matrix.

\medskip
\noindent\textbf{(H1)} \emph{Quaternion coordinates and the group}
\cite[Proposition F.1]{Ch}, \cite[Proposition 2.1 and Appendix A]{Go}. For every
object of the list there are maps
\[
b:\Hom^0_P(X_j,X_{j'})\longrightarrow\HH
\]
for all pairs of labels, with the following properties.
\begin{enumerate}[label=\textup{(b\arabic*)}]
\item $b$ is additive, $b(s's)=b(s')b(s)$, $b(1)=1$, and $b(es)=\tau(e)b(s)$ for
$e\in P$.
\item $b(s^\dagger)=\overline{b(s)}$, the conjugate quaternion. Hence
$b(s)\overline{b(s)}=\tau(s^\dagger s)$.
\end{enumerate}
There is a finite set of primes, which may be enlarged, outside which the following
holds; the primes outside this set are called the retained primes. For every retained
prime $p$ and every local evaluation $\omega$ at $p$ in the sense of \cite{Ch}, there are a place
$w$ of $N$ above $p$, with arithmetic Frobenius $a\in\Sigma$, and maps $b_\omega$ with
the properties \textup{(b1)} and \textup{(b2)} on the spaces of $P$-linear
homomorphisms up to isogeny between the special fibres $\overline X_j$ at $w$, such
that
\begin{enumerate}[label=\textup{(b\arabic*)},resume]
\item $b_\omega(\bar s)=b(s)$ for the reduction $\bar s$ of
$s\in\Hom^0_P(X_j,X_{j'})$.
\end{enumerate}
Let $\Phi_{a,j}:\overline X_j\to\overline X_{aj}$ be the relative Frobenius morphism.
It satisfies $\Phi_{a,j}^\dagger\Phi_{a,j}=p$, because the pull-back by $\Phi_{a,j}$ of
the Frobenius twist of a line bundle is its $p$-th power. Put
$r(a,j)=p^{-1/2}b_\omega(\Phi_{a,j})$, a quaternion of norm one. Consider
the compact group of pairs $(y,U)$, where $y\in\Sigma$ and $U$ is a block matrix on
$\bigoplus_j\C^2$, the sum being over all labels of all objects, whose only nonzero
blocks are $U_{yj,j}\in\mathrm{SU}(2)$. The local element at $p$ is
\[
h_p=(a,U),\qquad U_{aj,j}=r(a,j).
\]
It depends on $\omega$, and is regarded as a random element. Let $H$ be the closed
subgroup generated by the supports of the $h_p$, for the retained primes $p$. The
projection $H\to\Sigma$ is surjective. For $D\subset N$ let $H_D$ be the inverse image
of $\Sigma_D$.

\medskip
\noindent\textbf{(H2)} \emph{The estimates} \cite[Theorem 2.2]{Go}. Let $U$ be a
continuous finite-dimensional unitary representation of $H$ without nonzero fixed
vectors, and put $b(p,j)=\mathbf E_p\Tr U(h_p^{\,j})$, the expectation being over the
local evaluations. Then, with $l=j\log p$,
\[
\re\sum_{l<X}(X-l)(\log p)\,b(p,j)\,e^{-(1/2+i\alpha)l}\le C_U\,X\log(2+|\alpha|)
\qquad(X\ge1,\ \alpha\in\R),
\]
\[
\sum_{p^j\le x}(\log p)\,b(p,j)\ll_U\sqrt x\,\log^2(2x).
\]

\medskip
The statement \textup{(H1)} collects what is proved in \cite[Appendix A]{Go}, in the
notation used there: the maps $b$ and $b_\omega$ are the quaternion coordinates of
\cite[Proposition F.1]{Ch}, the blocks $r(a,j)$ and the element $h_p$ are defined in
\cite[Appendix A]{Go}, and the surjectivity is part of \cite[Proposition 2.1]{Go}. A
change of coordinates by quaternions of norm one $u_j$ at the labels replaces $b(s)$ by
$u_{j'}b(s)u_j^{-1}$ and the blocks accordingly, and it preserves all the properties.
Both statements hold for an arbitrary number field $F$ \cite[\S2.1]{Go}. We do not use
\cite[\S3]{Go}, where the group $H$ is identified when $F$ is totally real or CM.

For $h\in H$ with image $y\in\Sigma$ we write $h_{yj,j}$ for its blocks. Let
$D\subset N$ be a field, $p$ a retained prime and $h_p$ a local element, with place $w$
and Frobenius $a$. The orbits of $a$ on $\Sigma/\Sigma_D$ correspond to the places $v$
of $D$ above $p$: if $x\Sigma_D$ lies in the orbit, then $v=(x^{-1}w)|_D$, and the
residue degree $f_v$ is the length of the orbit. For a lift $\tilde x\in H$ of $x$ put
\begin{equation}\label{eq:hv}
h_v=\tilde x^{-1}h_p^{\,f_v}\tilde x\in H_D .
\end{equation}
Its image in $\Sigma_D$ is a Frobenius element at $v$. For a given local element
$h_p$, its conjugacy class in $H_D$ does not depend on the choices: replacing $x$ by
$a^rxs$ with $s\in\Sigma_D$ replaces $\tilde x$ by $h_p^{\,r}\tilde xd$ for some
$d\in H_D$, and $h_v$ by its conjugate by $d$. This is the argument of
\cite[Proposition 2.1 \textup{(ii)}]{Go}. That the traces which we consider do not
depend on the local evaluation either will be checked in each case.

\begin{lem}[{\cite[Corollary 2.3]{Go}}]\label{lem:ind}
Assume \textup{(H2)}. Let $D\subset N$ be a field and $W$ a continuous
finite-dimensional unitary representation of $H_D$ without nonzero fixed vectors, such
that $\Tr W(h_v^{\,j})$ takes a single value $b(v,j)$ on the support of $h_v$, for all
places $v$ of $D$ above the retained primes and all $j\ge1$. Then, with
$y=j\log q_v$,
\begin{gather*}
\re\sum_{y<X}(X-y)(\log q_v)\,b(v,j)\,e^{-(1/2+i\alpha)y}\le C_W\,X\log(2+|\alpha|)
\qquad(X\ge1,\ \alpha\in\R),\\
\sum_{q_v^j\le x}(\log q_v)\,b(v,j)\ll_W\sqrt x\,\log^2(2x).
\end{gather*}
\end{lem}

\begin{proof}
Let $U$ be the representation of $H$ induced from $W$. It has no nonzero fixed vectors
by Frobenius reciprocity. Since $H/H_D=\Sigma/\Sigma_D$, the formula for the character
of an induced representation gives
$(\log p)\Tr U(h_p^{\,m})=\sum_{v|p,\ f_v|m}(\log q_v)\Tr W(h_v^{\,m/f_v})$, because an
orbit of length $f_v$ contributes $f_v$ fixed points when $f_v$ divides $m$ and none
otherwise. As $p^m=q_v^{m/f_v}$, the two sums of \textup{(H2)} for $U$ are the sums of
the statement.
\end{proof}

In \cite{Go} this lemma, and the statement on the class of $h_v$ which precedes it, are
made for the fields $D$ containing $F$. The proofs do not use this: they involve only
the groups $H$, $H_D$ and $\Sigma$. We shall apply both to $D=K$ and $F=K_1$.

\subsection{Naturality}\label{app:nat}
\begin{lem}\label{lem:nat}
Assume \textup{(H1)}. Let $h\in H$ have image $y\in\Sigma$, let $j,j'$ be labels of the
same object and $s\in\Hom^0_P(X_j,X_{j'})$. Then
\begin{equation}\label{eq:nat}
h_{yj',j'}\;b(s)=b({}^ys)\;h_{yj,j}.
\end{equation}
\end{lem}

\begin{proof}
Let $h=h_p$ be a local element, with place $w$ and Frobenius $a$. The reduction of
${}^as$ at $w$ is the Frobenius twist of $\bar s$, so
$\Phi_{a,j'}\circ\bar s=\overline{{}^as}\circ\Phi_{a,j}$ by the naturality of the
relative Frobenius. Applying $b_\omega$ and using \textup{(b1)} and \textup{(b3)} we
get $r(a,j')b(s)=b({}^as)r(a,j)$, which is \eqref{eq:nat} for $h_p$. If
\eqref{eq:nat} holds for $h$ with image $y$ and for $h'$ with image $y'$, for all
labels and all $s$, then
\[
(hh')_{yy'j',j'}\,b(s)=h_{yy'j',y'j'}\,h'_{y'j',j'}\,b(s)
=h_{yy'j',y'j'}\,b({}^{y'}s)\,h'_{y'j,j}=b({}^{yy'}s)\,(hh')_{yy'j,j},
\]
and it holds for $h^{-1}$, with ${}^ys$ in place of $s$. It is a closed condition. So
it holds on $H$.
\end{proof}

For the endomorphisms $s$ of a single $X_j$ which commute with $P$ this is the
commutation relation of \cite[Appendix A]{Go}.

\begin{lem}\label{lem:frob}
Assume \textup{(H1)}. Let $h_p$ be a local element with place $w$ and Frobenius $a$,
let $j$ be a label and $f\ge1$. Then the block of $h_p^{\,f}$ from $j$ to $a^fj$ is
$p^{-f/2}b_\omega(\Phi)$, where $\Phi:\overline X_j\to\overline X_{a^fj}$ is the
composite of the $f$ relative Frobenius morphisms. If $T$ is a $P$-linear endomorphism up to isogeny
of $\overline X_j$, then the trace and the determinant of the matrix $b_\omega(T)$ are
the trace and the determinant of $T$ on the component at $\tau$ of the $\ell$-adic Tate
module of $\overline X_j$, for $\ell\ne p$.
\end{lem}

\begin{proof}
The first assertion follows from \textup{(b1)}, since $\Phi$ is the composite of the
maps $\Phi_{a,a^ij}$. For the second, $T+T^\dagger=e$ and $T^\dagger T=n$ lie in $P$,
so by \textup{(b1)} and \textup{(b2)} the reduced trace and norm of $b_\omega(T)$ are
$\tau(e)$ and $\tau(n)$. On the Tate module, the components at different embeddings of
$P$ are orthogonal for the Weil pairing, because $P$ is fixed by the Rosati
involution. So the component at $\tau$ is a symplectic plane, and $T^\dagger$ acts on
it as the adjoint of $T$, which in dimension two is $\Tr(T)-T$. So the trace and the determinant of $T$ on this plane are $\tau(e)$ and
$\tau(n)$ as well.
\end{proof}

\subsection{Real multiplication over \texorpdfstring{$K_1$}{K1}}\label{app:rm}
We now assume that we are in case \textup{(b)}.

\begin{lem}\label{lem:allirr}
For every embedding $\sigma_1$ of $E$ the representation $V_{\sigma_1}$ is strongly
irreducible.
\end{lem}

\begin{proof}
Let $G'$ be an open subgroup of $G_K$, with fixed field $K'$, and let $C$ be the
centralizer of $E$ in $\End^0_{K'}(A)$. By Faltings \cite{Fa},
$C\otimes\overline{\Q}_\ell=\prod_{\sigma_1}\End_{G'}(V_{\sigma_1})$, and the factor at
$\sigma_1$ is $C\otimes_{E,\sigma_1}\overline{\Q}_\ell$, of dimension $\dim_EC$. For
$\sigma_1=\sigma$ this dimension is one. So it is one for every $\sigma_1$, and since
$V_{\sigma_1}|_{G'}$ is semisimple it is irreducible.
\end{proof}

\begin{lem}\label{lem:rmfactor}
Let $F$ be a number field, $A'$ an abelian variety over $F$ and $W$ a two-dimensional
representation of $G_F$ over $\overline{\Q}_\ell$ which is strongly irreducible, has
determinant $\chi_\ell$, and occurs in $V_\ell(A')\otimes\overline{\Q}_\ell$. Let $B$ be
a simple factor of $A'$ over $F$ such that $W$ occurs in
$V_\ell(B)\otimes\overline{\Q}_\ell$, let $D_B=\End^0_F(B)$ and let $Z$ be its center.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Z$ is a totally real field, and $D_B$ is either $Z$ or a totally indefinite
quaternion algebra over $Z$. One has
\[
V_\ell(B)\otimes\overline{\Q}_\ell=\bigoplus_{\nu:Z\to\overline{\Q}_\ell}U_\nu\otimes M_\nu,
\]
where the $U_\nu$ are irreducible, two-dimensional and pairwise non-isomorphic
representations of $G_F$, and $D_B$ acts on $M_\nu$ through
$D_B\otimes_{Z,\nu}\overline{\Q}_\ell\simeq\End(M_\nu)$. There is an embedding $\nu_0$
with $U_{\nu_0}\simeq W$.
\item There is a totally real field $P\subset D_B$ of degree $\dim B$ and containing
$Z$, and for an embedding $\tau$ of $P$ above $\nu_0$ the component $V_\tau$ of
$V_\ell(B)$ is isomorphic to $W$.
\end{enumerate}
\end{lem}

\begin{proof}
Let $[D_B:Z]=t^2$. By Faltings \cite{Fa}, $V_\ell(B)$ is semisimple and
$\End_{G_F}V_\ell(B)=D_B\otimes\Q_\ell$. This gives the decomposition, with $U_\nu$
irreducible and pairwise non-isomorphic, $M_\nu$ of dimension $t$, and $Z$ acting on
the $\nu$-th summand through $\nu$. Since $V_\ell(B)$ is free over $Z\otimes\Q_\ell$,
all $U_\nu$ have the same dimension, which is two because $W\simeq U_{\nu_0}$ for some
$\nu_0$. Thus $\dim B=t\,[Z:\Q]$.

Choose a polarization of $B$ over $F$, with Rosati involution $x\mapsto x^\dagger$ on
$D_B$. The Weil pairing satisfies $\langle dx,y\rangle=\langle x,d^\dagger y\rangle$,
so it pairs the $\nu$-th summand with the $\nu\circ\dagger$-th one, and
$U_{\nu\circ\dagger}\simeq U_\nu^\vee\otimes\chi_\ell$. Since $\det W=\chi_\ell$ we
have $W^\vee\otimes\chi_\ell\simeq W$, hence $\nu_0\circ\dagger=\nu_0$ and $\dagger$ is
trivial on $Z$. By the positivity of the Rosati involution, $Z$ is totally real. The
rational homology of $B$ is a vector space over the division algebra $D_B$, so
$t^2[Z:\Q]$ divides $2\dim B=2t[Z:\Q]$, and $t=1$ or $2$. If $t=1$ we take $P=Z$.

Suppose that $t=2$, so that $D_B$ is a quaternion algebra over $Z$. On the summand
$W\otimes M_{\nu_0}$ the Weil pairing is the tensor product of the equivariant pairing
of $W$ with values in $\overline{\Q}_\ell(1)$, which is unique up to a scalar and
alternating, and of a nondegenerate bilinear form on $M_{\nu_0}$. Since the Weil
pairing is alternating, this form is symmetric. So the involution induced by
$\dagger$ on $\End(M_{\nu_0})=D_B\otimes_{Z,\nu_0}\overline{\Q}_\ell$ is the adjunction
for a symmetric form in dimension two, and its fixed points form a space of dimension
three. Hence the elements of $D_B$ fixed by $\dagger$ form a space of dimension three
over $Z$, and there is $x\in D_B$, not in $Z$, with $x^\dagger=x$. The field $P=Z(x)$
is quadratic over $Z$ and fixed by $\dagger$. It is totally real, because its
elements are self-adjoint for the positive definite form attached to the polarization
on the real homology of $B$. At every real place of $Z$ the algebra $D_B$ then
contains $\R\times\R$, so $D_B$ is totally indefinite. In both cases $[P:\Q]=\dim B$,
and $P\otimes_{Z,\nu_0}\overline{\Q}_\ell$ acts on $M_{\nu_0}$, of dimension $t$,
through its $t$ embeddings, each on a line. So for an embedding $\tau$ of $P$ above
$\nu_0$ the component $V_\tau$ is isomorphic to $W$.
\end{proof}

We apply Lemma \ref{lem:rmfactor} to $F=K_1$, $A'=A_{K_1}$ and
$W=V_\sigma|_{G_{K_1}}$, whose determinant is $\chi_\ell$ by the definition of $K_1$.
We obtain $B$, $D_B$, $Z$, $\nu_0$, $P$ and $\tau$, and we fix an isomorphism of the
component $V_\tau$ of $V_\ell(B)$ with the space of $V_\sigma$, compatible with
$G_{K_1}$. By Lemma \ref{lem:pol} there is a polarization $\lambda$ of $B$ over $K_1$
whose Rosati involution $\dagger$ fixes $P$; it preserves $D_B$ and is trivial on $Z$.
For $\delta\in\Delta$ let $B^\delta$ be the conjugate of $B$, an abelian variety over
$K_1$, with the conjugate polarization, and let $d\mapsto d^\delta$ be the isomorphism
of $D_B$ with $\End^0_{K_1}(B^\delta)$. For $\gamma\in G_K$ with image $\delta$ let
$\gamma_*:V_\ell(B)\to V_\ell(B^\delta)$ be the isomorphism induced by the action of
$\gamma$ on the points.

\begin{lem}\label{lem:descent}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\delta\in\Delta$ there is an element $\mu_\delta$ of
$\Hom_{K_1}(B^\delta,B)\otimes\Q$, invertible, such that
$\mu_\delta\circ d^\delta=d\circ\mu_\delta$ for all $d\in D_B$. It is unique up to
$Z^\times$, and we take $\mu_1=1$.
\item There are $c(\delta,\delta')\in Z^\times$ and totally positive $n_\delta\in Z$
such that
\[
\mu_\delta\circ\mu_{\delta'}^{\,\delta}=c(\delta,\delta')\,\mu_{\delta\delta'},
\qquad \mu_\delta^\dagger\mu_\delta=n_\delta^{\,\delta}.
\]
\item For $\gamma\in G_K$ with image $\delta$ put
$r(\gamma)=V_\ell(\mu_\delta)\circ\gamma_*$. It commutes with $D_B$, and on the
component $V_\tau$ it acts as $\alpha(\delta)V_\sigma(\gamma)$ for a scalar
$\alpha(\delta)\in\C^\times$ which depends only on $\delta$. One has
\[
\alpha(\delta)\alpha(\delta')=\nu_0(c(\delta,\delta'))\,\alpha(\delta\delta'),
\qquad
\alpha(\delta)^2=\nu_0(n_\delta)\,\varepsilon_0(\delta)^{-1}.
\]
\end{enumerate}
\end{lem}

In particular $\alpha(\delta)=t_\delta\zeta_\delta$ with
$t_\delta=\nu_0(n_\delta)^{1/2}>0$ and $\zeta_\delta$ a root of unity such that
$\zeta_\delta^2=\varepsilon_0(\delta)^{-1}$.

\begin{proof}
(i) The map $\gamma_*$ satisfies $\gamma_*\circ d=d^\delta\circ\gamma_*$ and
$\gamma_*\circ x=(\gamma x\gamma^{-1})\circ\gamma_*$ for $x\in G_{K_1}$. So
$V_\ell(B^\delta)\otimes\overline{\Q}_\ell$ is the sum of the representations
$U_\nu^\gamma\otimes M_\nu$, where $U_\nu^\gamma$ is the conjugate of $U_\nu$ by
$\gamma$, and $Z$ acts on the $\nu$-th summand through $\nu$. Each $U_\nu$ occurs in
$V_\ell(A)\otimes\overline{\Q}_\ell$, so it is the restriction to $G_{K_1}$ of some
$V_{\sigma_1}$, by Lemma \ref{lem:allirr}; hence $U_\nu^\gamma\simeq U_\nu$. So
there is a nonzero homomorphism of representations of $G_{K_1}$ from
$V_\ell(B^\delta)\otimes\overline{\Q}_\ell$ to $V_\ell(B)\otimes\overline{\Q}_\ell$. By
Faltings \cite{Fa} there is a nonzero element $s_0$ of
$\Hom_{K_1}(B^\delta,B)\otimes\Q$. It is invertible because both
varieties are simple. Every homomorphism $B^\delta\to B$ maps the $\nu$-th
summand to the $\nu$-th summand, because the $U_\nu$ are pairwise non-isomorphic, so
it intertwines $z^\delta$ and $z$ for $z\in Z$. Hence
$d\mapsto s_0d^\delta s_0^{-1}$ is an automorphism of the central simple $Z$-algebra
$D_B$. It is inner, equal to conjugation by some $q$, and $\mu_\delta=q^{-1}s_0$ has
the required property. Two choices differ by an element of $D_B$ which commutes with
$D_B$.

(ii) The element $\mu_\delta\circ\mu_{\delta'}^{\,\delta}$ of
$\Hom_{K_1}(B^{\delta\delta'},B)\otimes\Q$ has the property which characterizes
$\mu_{\delta\delta'}$ up to $Z^\times$. Taking adjoints in
$\mu_\delta d^\delta=d\mu_\delta$ gives
$(d^\dagger)^\delta\mu_\delta^\dagger=\mu_\delta^\dagger d^\dagger$, so
$\mu_\delta^\dagger\mu_\delta$ commutes with $D_B^{\,\delta}$ and is of the form
$n_\delta^{\,\delta}$ with $n_\delta\in Z$. It is totally positive by the positivity of
the Rosati involution.

(iii) We have $r(\gamma)d=V_\ell(\mu_\delta)d^\delta\gamma_*=d\,r(\gamma)$. So
$r(\gamma)$ preserves $V_\tau$. For $x\in G_{K_1}$ we have
$r(\gamma)x\,r(\gamma)^{-1}=\gamma x\gamma^{-1}$ on $V_\ell(B)$, because $\mu_\delta$
is defined over $K_1$, and $r(\gamma x)=r(\gamma)x$. The same relations hold for
$V_\sigma(\gamma)$. So $V_\sigma(\gamma)^{-1}r(\gamma)$ commutes with $G_{K_1}$ on
$V_\tau$, which is irreducible, and it is a scalar depending only on $\delta$. Next,
\[
r(\gamma)r(\gamma')=V_\ell(\mu_\delta)\,\gamma_*\,V_\ell(\mu_{\delta'})\,\gamma'_*
=V_\ell(\mu_\delta\circ\mu_{\delta'}^{\,\delta})\,(\gamma\gamma')_*
=c(\delta,\delta')\,r(\gamma\gamma'),
\]
and $c(\delta,\delta')$ acts on $V_\tau$ by $\nu_0(c(\delta,\delta'))$. This gives the
first relation. For the second, let $\langle\ ,\ \rangle$ and
$\langle\ ,\ \rangle^\delta$ be the Weil pairings of $\lambda$ and of its conjugate.
Then $\langle\gamma_*x,\gamma_*y\rangle^\delta=\chi_\ell(\gamma)\langle x,y\rangle$ and
$\langle\mu_\delta x',\mu_\delta y'\rangle=\langle n_\delta^{\,\delta}x',y'\rangle^\delta$,
so $r(\gamma)$ multiplies the Weil pairing on $V_\tau$ by
$\nu_0(n_\delta)\chi_\ell(\gamma)$. On this plane the pairing is alternating, so this
factor is the determinant of $r(\gamma)$. Since
$\det V_\sigma(\gamma)=\chi_\ell(\gamma)\varepsilon_0(\delta)$, the relation follows.
\end{proof}

\subsection{The representations of \texorpdfstring{$H_K$}{HK}}\label{app:rep}
We apply the construction of Section \ref{app:go} over $F=K_1$ to the list consisting
of two marked objects: the variety $B$ with the field $P$, the embedding $\tau$ and a
line bundle attached to $\lambda$; and the variety $B_\psi$, restricted to $K_1$, with
the field $T^+$, the restriction $\tau^+$ to $T^+$ of the given embedding of $T$ in
$\C$, and a line bundle attached to a polarization over $K$ whose Rosati involution
fixes $T^+$, which exists by Lemma \ref{lem:pol}. In case \textup{(a)} the list
consists of $B_\psi$ alone and $K_1=K$. We fix the Hecke character $\varepsilon$ of
finite order, and in case \textup{(a)} the Artin representation $\rho$, and we enlarge
$N$ so that it contains the fields cut out by them. We put in the finite set of
excluded primes of \textup{(H1)} the primes below the places of bad reduction or of
ramification, and the prime $\ell$. The labels of each object are the elements of
$\Sigma/\Sigma_{K_1}$. This set
contains $\Delta=\Sigma_K/\Sigma_{K_1}$, and for $\delta\in\Delta$ the object
$X_\delta$ is $B^\delta$, respectively $B_\psi$ itself, with its conjugate structures.
We write $1$ for the label $\Sigma_{K_1}$. We assume \textup{(H1)}.

\begin{prop}\label{prop:R}
In case \textup{(b)}, for $h\in H_K$ with image $\delta\in\Delta$, let $h_{\delta,1}$ be its block from the
label $1$ to the label $\delta$ for the object $B$, and put
\[
R(h)=\zeta_\delta^{-1}\,t_\delta^{-1}\,b(\mu_\delta)\,h_{\delta,1}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item $R$ is a continuous unitary representation of $H_K$ on $\C^2$.
\item Let $v$ be a place of $K$ above a retained prime and let $h_v\in H_K$ be as in
\eqref{eq:hv}. Then $R(h_v)$ has the characteristic polynomial of
$q_v^{-1/2}V_\sigma(\Frob_v)$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) By \textup{(b2)} and Lemma \ref{lem:descent} the quaternion $b(\mu_\delta)$ has
norm $\tau(n_\delta)=t_\delta^2$, so $R(h)$ is unitary. Let $h,h'\in H_K$ have images
$y,y'$ in $\Sigma_K$ and $\delta,\delta'$ in $\Delta$. Since $\mu_{\delta'}$ is defined
over $K_1$, its conjugate by $y$ is $\mu_{\delta'}^{\,\delta}$, and
Lemma \ref{lem:nat} gives
$h_{\delta,1}\,b(\mu_{\delta'})=b(\mu_{\delta'}^{\,\delta})\,h_{\delta\delta',\delta'}$.
Hence
\[
b(\mu_{\delta\delta'})\,(hh')_{\delta\delta',1}
=b(\mu_{\delta\delta'})\,b(\mu_{\delta'}^{\,\delta})^{-1}\,h_{\delta,1}\,
b(\mu_{\delta'})\,h'_{\delta',1}
=\nu_0(c(\delta,\delta'))^{-1}\,b(\mu_\delta)\,h_{\delta,1}\,b(\mu_{\delta'})\,h'_{\delta',1},
\]
where we used \textup{(b1)} and Lemma \ref{lem:descent} \textup{(ii)}. Therefore
\[
R(hh')=\frac{\alpha(\delta)\alpha(\delta')}{\nu_0(c(\delta,\delta'))\,\alpha(\delta\delta')}
\,R(h)R(h')=R(h)R(h')
\]
by Lemma \ref{lem:descent} \textup{(iii)}. Continuity is clear.

(ii) Write $h_v=\tilde x^{-1}h_p^{\,f}\tilde x$ as in \eqref{eq:hv}, with $f=f_v$, and
let $\delta$ be the image of $x^{-1}a^fx$ in $\Delta$, which is the Frobenius of $v$ in
$\Delta$. Let $[x]$ be the label $x\Sigma_{K_1}$. The block of $h_v$ from $1$ to
$\delta$ is
\[
(h_v)_{\delta,1}=\bigl(\tilde x_{[a^fx],\delta}\bigr)^{-1}\,
(h_p^{\,f})_{[a^fx],[x]}\;\tilde x_{[x],1},
\]
and by Lemma \ref{lem:nat} for $\tilde x$ and $s=\mu_\delta$ we have
$\tilde x_{[x],1}\,b(\mu_\delta)=b({}^x\mu_\delta)\,\tilde x_{[a^fx],\delta}$. Together
with Lemma \ref{lem:frob} this gives
\[
R(h_v)=\zeta_\delta^{-1}\,(t_\delta\sqrt{q_v})^{-1}\;
\tilde x_{[x],1}^{-1}\;b_\omega(T_x)\;\tilde x_{[x],1},
\qquad T_x=\overline{{}^x\mu_\delta}\circ\Phi,
\]
where $\Phi:\overline X_{[x]}\to\overline X_{[a^fx]}$ is as in Lemma \ref{lem:frob}, and we used \textup{(b3)}. Here $T_x$ is a $P$-linear endomorphism up to
isogeny of the special fibre of $X_{[x]}$ at $w$. By Lemma \ref{lem:frob} the matrix
$b_\omega(T_x)$ has the trace and the determinant of $T_x$ on the component at $\tau$
of the Tate module. By transport of structure by $x$, these are the trace and the
determinant of $\bar\mu_\delta\circ\Phi$ on the component at $\tau$ of the Tate module
of the special fibre of $B$ at the place $x^{-1}w$, which lies above $v$. Under the
identification of the Tate module of $B$ with that of its special fibre, this
endomorphism is $r(\gamma)=V_\ell(\mu_\delta)\circ\gamma_*$ for a Frobenius element
$\gamma$ at $x^{-1}w$ over $v$. By Lemma \ref{lem:descent} \textup{(iii)}, on $V_\tau$
we have $r(\gamma)=t_\delta\zeta_\delta V_\sigma(\gamma)$. So $R(h_v)$ and
$q_v^{-1/2}V_\sigma(\gamma)$ have the same trace and the same determinant.
\end{proof}

\begin{prop}\label{prop:Lambda}
There is a continuous character $\Lambda:H_K\to\C^\times$ of absolute value one such
that $\Lambda(h_v)=\psi_u(v)$ for every place $v$ of $K$ above a retained prime and
every $h_v$ as in \eqref{eq:hv}.
\end{prop}

\begin{proof}
For the object $B_\psi$ and $\delta\in\Delta$ the identity of $B_\psi$ is an element
$\iota_\delta$ of $\Hom^0_{T^+}(X_\delta,X_1)$, with
$\iota_\delta^\dagger\iota_\delta=1$ and
$\iota_\delta\circ\iota_{\delta'}^{\,\delta}=\iota_{\delta\delta'}$. The computation of
Proposition \ref{prop:R} \textup{(i)}, with $\mu_\delta$ replaced by $\iota_\delta$ and
$\alpha$ by $1$, shows that $R_\psi(h)=b(\iota_\delta)h_{\delta,1}$ is a continuous
homomorphism from $H_K$ to $\mathrm{SU}(2)$. For $c\in T$, acting on $X_1$, the
conjugate of $c$ by an element of $\Sigma_K$ with image $\delta$ is $c$ acting on
$X_\delta$, because $c$ is defined over $K$. So Lemma \ref{lem:nat} gives
$h_{\delta,1}b(c)=b(c|_{X_\delta})h_{\delta,1}$, and since $\iota_\delta$ commutes with
the action of $c$ we get $R_\psi(h)b(c)=b(c)R_\psi(h)$. By \textup{(b1)} the map $b$
restricted to $T$ is a homomorphism of rings which is $\tau^+$ on $T^+$, so it
extends to an embedding of $T\otimes_{T^+,\tau^+}\R\simeq\C$ in $\HH$. After a change of
coordinates at the labels we may assume that $b(c)$ is the diagonal matrix with
entries $\varrho(c),\overline{\varrho(c)}$, where $\varrho$ is the given embedding of
$T$ in $\C$. Then $R_\psi(h)$ is diagonal, and we let $\Lambda(h)$ be its first entry.

Let $h_v=\tilde x^{-1}h_p^{\,f}\tilde x$. As in the proof of
Proposition \ref{prop:R} \textup{(ii)},
\[
R_\psi(h_v)=q_v^{-1/2}\,\tilde x_{[x],1}^{-1}\,b_\omega(\pi_x)\,\tilde x_{[x],1},
\]
where $\pi_x$ is the Frobenius endomorphism of the special fibre of $X_{[x]}$, the
conjugate of $B_\psi$ by $x$, over the residue field of the place of $K$ below $w$. The
Frobenius endomorphism of the reduction of $B_\psi$ at $v$ is the reduction of
$\psi(\mathfrak p_v)\in T$, as recalled in Section \ref{sec:hecke}. By transport of
structure, $\pi_x$ is the reduction of the conjugate ${}^x\psi(\mathfrak p_v)$. So
$b_\omega(\pi_x)=b({}^x\psi(\mathfrak p_v))$ by \textup{(b3)}, and
Lemma \ref{lem:nat} for $\tilde x$ gives
$R_\psi(h_v)=q_v^{-1/2}\,b(\psi(\mathfrak p_v))$. Its first entry is
$q_v^{-1/2}\varrho(\psi(\mathfrak p_v))=\psi_u(v)$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:app}}\label{app:proof}
Let $\varepsilon$ be a Hecke character of $K$ of finite order and $k\in\mathbf Z$. We
regard $\varepsilon$, and in case \textup{(a)} the Artin representation $\rho$, as
representations of $H_K$ through the surjection $H_K\to\Sigma_K$; on $h_v$ they take
the values of $\varepsilon$ and $\rho$ on a Frobenius element at $v$. Let
\[
W=R\otimes\varepsilon\otimes\Lambda^k\quad\text{in case \textup{(b)}},\qquad
W=\rho\otimes\varepsilon\otimes\Lambda^k\quad\text{in case \textup{(a)}}.
\]
It is a continuous unitary representation of $H_K$, and by
Propositions \ref{prop:R} and \ref{prop:Lambda} we have
$\Tr W(h_v^{\,j})=b(v,j)$, the number defined in \eqref{eq:b}, for all places $v$ of
$K$ above the retained primes, for every element of the support of $h_v$. By
Lemma \ref{lem:ind} with $D=K$, the estimates \eqref{eq:one} and \eqref{eq:two} hold
for the set $S$ of places above the excluded primes, hence for every $S$,
provided that $W$ has no nonzero fixed vector. It remains to prove this.

Suppose that $W$ has a nonzero fixed vector. Then $1$ is an eigenvalue of $W(h_v)$ for
every $v$ outside $S$.

Case \textup{(a)}. If $k=0$, then $W=\rho\otimes\varepsilon$ is an irreducible
representation of the finite group $\Sigma_K$ with a fixed vector, so it is trivial,
which is excluded in \textup{(G$_K$)}. If $k\ne0$, then $\psi_u(v)^{-k}$ is an
eigenvalue of $(\rho\otimes\varepsilon)(\Frob_v)$, hence a root of unity of order
dividing a fixed integer $m$. So
$\psi(\mathfrak p_v)^{2km}=q_v^{km}$ for all $v$ outside $S$.
By the Chebotarev density theorem there is a retained prime $p$ which splits
completely in the Galois closure over $\Q$ of the ray class field of $K$ modulo the
conductor $\mathfrak f$ of $\psi$. A place $v$ of $K$ above $p$ has degree one,
$\mathfrak p_v\ne\bar{\mathfrak p}_v$, and $\mathfrak p_v=(\varpi)$ with
$\varpi\equiv1$ modulo $\mathfrak f$, so that $\psi(\mathfrak p_v)=\varpi$ and
$\varpi^{2km}=(\varpi\bar\varpi)^{km}$. Then
$\varpi/\bar\varpi$ is a root of unity and $\mathfrak p_v=\bar{\mathfrak p}_v$, which
is absurd.

Case \textup{(b)}. For every $v$ outside $S$ one of the eigenvalues of
$q_v^{-1/2}V_\sigma(\Frob_v)$ is $\theta(v)=\varepsilon(v)^{-1}\psi_u(v)^{-k}$, and the
other one is $\varepsilon_0(v)\theta(v)^{-1}$. Their quotient is $\xi(v)$, where
$\xi=\theta^2\varepsilon_0^{-1}=\varepsilon^{-2}\varepsilon_0^{-1}\psi_u^{-2k}$. Since
$\psi_u^2=\psi^2|\cdot|$, the character $\xi$ is an algebraic Hecke character, for
every $k$, and it has an $\ell$-adic character $\xi_\ell$. So the trace of $\Frob_v$
on the representation $\End(V_\sigma)=V_\sigma\otimes V_\sigma^*$ of $G_K$ is
$2+\xi(v)+\xi(v)^{-1}$, for all $v$ outside $S$. This representation is semisimple, as
a tensor product of semisimple representations in characteristic zero. Hence it is
isomorphic to $\mathbf 1\oplus\mathbf 1\oplus\xi_\ell\oplus\xi_\ell^{-1}$, and the
space of its invariants has dimension at least two. This contradicts Schur's lemma,
because $V_\sigma$ is irreducible. This proves Theorem \ref{thm:app}.

\subsection{Remarks}
\begin{rem}\label{rem:appused}
The proof uses the estimates only through \textup{(H2)}, that is, through
\cite[Theorem 2.2]{Go} for the group $H$ attached to a family over the field $K_1$. It
uses the construction of $H$ through \textup{(H1)}, in the explicit form given in
\cite[Appendix A]{Go}, and not only through the statement of
\cite[Proposition 2.1]{Go}; in particular Lemma \ref{lem:nat} extends the commutation
relation stated there for the endomorphisms of one conjugate to the homomorphisms
between two conjugates, by the same argument. No identification of the group $H$ is
needed, and no automorphic input: the representations $R$ and $\Lambda$ are defined by
formulas, and the absence of fixed vectors is proved directly.
\end{rem}

\begin{rem}
When the multiplication field $E$ is totally real we have $K_1=K$ and
$\mu_1=1$, and $R$ is the representation of $H_K$ on the plane of the marked object,
which is the representation used in \cite[\S3]{Go}. In general the representation of
$H_{K_1}$ on that plane is the restriction of $R$, and $R$ is the extension to $H_K$
which corresponds to $V_\sigma$ among the extensions of $V_\sigma|_{G_{K_1}}$ to $G_K$.
The quaternions $b(\mu_\delta)$ play the role of the elements denoted $Q_a$ in
\cite[\S5.2]{Ch}, where the case of an abelian variety over $\Q$ attached to a newform
with nebentypus is treated.
\end{rem}

\section*{AI disclosure}
During the preparation of this article, the authors used Claude (Anthropic) as an
assistant in mathematical research and manuscript preparation. Its use included
exploring proof strategies, checking mathematical arguments, investigating possible
simplifications, checking references, and drafting and revising the exposition under
the authors' direction. AI-generated suggestions were critically examined and revised
where necessary. The authors take full responsibility for the mathematical content,
proofs, and conclusions of the article.

ChatGPT (OpenAI) assisted with a subsequent mathematical review,
reference checks and proposed revisions.


\begin{thebibliography}{HLTTT}
\bibitem[ACC]{ACC} P.~B.~Allen, F.~Calegari, A.~Caraiani, T.~Gee, D.~Helm,
B.~V.~Le~Hung, J.~Newton, P.~Scholze, R.~Taylor and J.~A.~Thorne, \emph{Potential
automorphy over CM fields}, Ann. of Math. 197 (2023), 897--1113. We use the numbering
of the version arXiv:1812.09999v2.
\bibitem[AN]{AN} P.~B.~Allen and J.~Newton, \emph{Monodromy for some rank two Galois
representations over CM fields}, Doc. Math. 25 (2020), 2487--2506.
\bibitem[BW]{BW} A.~Borel and N.~Wallach, \emph{Continuous cohomology,
discrete subgroups, and representations of reductive groups}, 2nd ed.,
Mathematical Surveys and Monographs 67, AMS, 2000.
\bibitem[CG]{CG} F.~Calegari and D.~Geraghty, \emph{Modularity lifting beyond the
Taylor--Wiles method}, Invent. Math. 211 (2018), 297--433.
\bibitem[CM]{CM} F.~Calegari and B.~Mazur, \emph{Nearly ordinary Galois deformations
over arbitrary number fields}, J. Inst. Math. Jussieu 8 (2009), 99--177.
\bibitem[Ch]{Ch} W.~Chen, \emph{The generalized Riemann hypothesis for weight two
newforms, their symmetric powers and Rankin--Selberg convolutions}, Hexagon
2612.04936v1, 20 December 2026, \url{https://hexagonmath.org/2612.04936v1}.
\bibitem[ChJ]{ChJ} W.~Chen, \emph{Joint Sato--Tate for elliptic curves over arbitrary
number fields}, Hexagon 2612.04779v1, 20 December 2026,
\url{https://hexagonmath.org/2612.04779v1}.
\bibitem[CN]{CN} A.~Caraiani and J.~Newton, \emph{On the modularity of elliptic curves
over imaginary quadratic fields}, arXiv:2301.10509v4, to appear in Camb. J. Math.
\bibitem[Co]{Co} J.~W.~Cogdell, \emph{Piatetski-Shapiro's work on converse theorems},
in: Automorphic forms and related geometry: assessing the legacy of
I.~I.~Piatetski-Shapiro, Contemp. Math. 614, Amer. Math. Soc., 2014.
\bibitem[Del]{Del} P.~Deligne, \emph{Les constantes des \'equations
fonctionnelles des fonctions $L$}, in \emph{Modular functions of one
variable II}, Lecture Notes in Math. 349, Springer, 1973, 501--597.
\bibitem[Fa]{Fa} G.~Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber
Zahlk\"orpern}, Invent. Math. 73 (1983), 349--366.
\bibitem[Fi]{Fi} L.~M.~Figueiredo, \emph{Serre's conjecture for imaginary quadratic
fields}, Compositio Math. 118 (1999), 103--122.
\bibitem[Go]{Go} D.~Goel, \emph{Generalized Riemann hypothesis proven for abelian
varieties with real multiplication over totally real and CM fields}, Hexagon
2612.05217v2, version of 22 December 2026,\\ \url{https://hexagonmath.org/2612.05217v2},
doi:10.5281/zenodo.25522508.
\bibitem[GoT]{GoT} D.~Goel, \emph{One universal tower makes elliptic curves and all
symmetric powers permanently automorphic}, Hexagon 2612.02879, 15 December
2026,\\ \url{https://hexagonmath.org/2612.02879}.
\bibitem[HLTT]{HLTT} M.~Harris, K.-W.~Lan, R.~Taylor and J.~Thorne, \emph{On the rigid
cohomology of certain Shimura varieties}, Res. Math. Sci. 3 (2016), Paper No. 37.
\bibitem[JL]{JL} H.~Jacquet and R.~P.~Langlands, \emph{Automorphic forms on
$\mathrm{GL}(2)$}, Lecture Notes in Math. 114, Springer, 1970.
\bibitem[JPSS]{JPSS} H.~Jacquet, I.~I.~Piatetski-Shapiro and J.~Shalika, \emph{Automorphic
forms on $\mathrm{GL}(3)$ I, II}, Ann. of Math. 109 (1979), 169--258.
\bibitem[La]{La} R.~P.~Langlands, \emph{Base change for $\mathrm{GL}(2)$}, Annals of
Mathematics Studies 96, Princeton University Press, 1980.
\bibitem[LR]{LR} J.-C.~Lario and A.~Rio, \emph{An octahedral-elliptic type equality in
$\mathrm{Br}_2(k)$}, C. R. Acad. Sci. Paris S\'er. I Math. 321 (1995), 39--44.
\bibitem[O]{O} OpenAI, \emph{The Riemann hypothesis for elliptic curves over $\Q$ and
their symmetric powers}, preprint, 19 December 2026,
\url{https://github.com/openai/math}.
\bibitem[OM]{OM} OpenAI, \emph{Modularity of elliptic curves over imaginary quadratic
fields}, preprint, 4 October 2026, \url{https://github.com/openai/math}.
\bibitem[OMT]{OMT} OpenAI, \emph{The Mumford--Tate conjecture for abelian varieties},
preprint, 11 December 2026, \url{https://github.com/openai/math}.
\bibitem[R]{R} L.~Demb\'el\'e, L.~Dieulefait, N.~Freitas and A.~Pacetti, \emph{Remarks on
Artin and Serre's conjectures}, preprint, 23 December 2026.
\bibitem[SBT]{SBT} N.~I.~Shepherd-Barron and R.~Taylor, \emph{Mod $2$ and mod $5$
icosahedral representations}, J. Amer. Math. Soc. 10 (1997), 283--298.
\bibitem[Sch]{Sch} P.~Scholze, \emph{On torsion in the cohomology of locally symmetric
varieties}, Ann. of Math. 182 (2015), 945--1066.
\bibitem[Se68]{Se68} J.-P.~Serre, \emph{Abelian $\ell$-adic representations and elliptic
curves}, W.~A.~Benjamin, 1968.

\bibitem[SGA7]{SGA7} A.~Grothendieck, \emph{Mod\`eles de N\'eron et monodromie}, in:
Groupes de monodromie en g\'eom\'etrie alg\'ebrique (SGA 7 I), Lecture Notes in Math.
288, Springer, 1972, 313--523.
\bibitem[Sh71]{Sh71} G.~Shimura, \emph{On the zeta-function of an abelian variety with
complex multiplication}, Ann. of Math. 94 (1971), 504--533.
\bibitem[Sh98]{Sh98} G.~Shimura, \emph{Abelian varieties with complex multiplication and
modular functions}, Princeton Mathematical Series 46, Princeton University Press, 1998.
\bibitem[Ta]{Ta} R.~Taylor, \emph{Remarks on a conjecture of Fontaine and Mazur},
J. Inst. Math. Jussieu 1 (2002), 125--143.
\bibitem[TaN]{TaN} J.~Tate, \emph{Number theoretic background}, in: Automorphic forms,
representations and $L$-functions (Corvallis, 1977), Proc. Sympos. Pure Math. 33,
Part 2, Amer. Math. Soc., 1979, 3--26.
\bibitem[To]{To} R.~Torrey, \emph{On Serre's conjecture over imaginary quadratic
fields}, J. Number Theory 132 (2012), 637--656.
\bibitem[Tu]{Tu} J.~Tunnell, \emph{Artin's conjecture for representations of octahedral
type}, Bull. Amer. Math. Soc. 5 (1981), 173--175.
\bibitem[Va]{Va} I.~Varma, \emph{Local--global compatibility for regular algebraic
cuspidal automorphic representations when $\ell\ne p$}, Forum Math. Sigma 12 (2024),
Paper No. e21.
\end{thebibliography}
\end{document}